\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.02in,textheight=8.73in,centering,headheight=15pt,headsep=14pt,footskip=28pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}

\usepackage{booktabs,enumitem,xcolor,tikz}
\usetikzlibrary{arrows.meta,calc}
\definecolor{mrink}{HTML}{154B59}
\definecolor{copper}{HTML}{9F4C1B}
\usepackage[pdfencoding=auto,unicode=true,colorlinks=true,linkcolor=mrink,citecolor=mrink,urlcolor=mrink,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Ordinary symmetric powers and the rank threshold for matroid representability},pdfauthor={Kevin Cui},pdfsubject={Matroid theory and tropical geometry},pdflang={en-US},pdfkeywords={matroids, ordinary symmetric powers, division rings, tropical ideals, excluded minors},pdfdisplaydoctitle=true}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{result}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\numberwithin{equation}{section}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\cl}{cl}
\DeclareMathOperator{\Sym}{Sym}
\newcommand{\FF}{\mathbb F}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\cB}{\mathcal B}
\newcommand{\cP}{\mathcal P}
\newcommand{\cH}{\mathcal H}
\newcommand{\arref}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\setlist{leftmargin=*,itemsep=3pt,topsep=5pt}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Ordinary symmetric powers and the rank\\[4pt]
threshold for matroid representability\par}
\vspace{10pt}
{\large\href{https://orcid.org/0009-0000-7935-6525}{Kevin Cui}\par}
\vspace{4pt}
{\small 31 December 2026\par}
\end{center}
\begin{abstract}
A field representation of a matroid gives ordinary symmetric powers in
every degree. We determine the least rank in which the converse fails.
In rank at most three, the existence of full-rank ordinary symmetric
powers in unbounded degrees forces a representation over a commutative
field. In rank four we construct a simple, $3$-connected counterexample
on $27$ elements. Its powers form a single compatible sequence over
a division ring of dimension $64$ over its center. The positive result
uses graphic products inside large powers to obtain a represented square
and transports the linear relations shared between lines. The negative
result uses commuting linear forms in characteristic two whose
coefficients need not commute. We also give finite certificates that
every proper minor of the example is representable over $\mathbb F_{2^{19}}$.
\end{abstract}

\section{Introduction}

Let $M$ be a finite matroid of rank $r$. If its elements are represented
by linear forms in $r$ variables over a field, then their products of
degree $d$ represent a matroid of rank $\binom{r+d-1}{d}$. Multiplication
by any fixed nonzero product recovers the labelled matroid in each
smaller degree. An \emph{ordinary symmetric power} asks only for the
matroids, their ranks and these restrictions. Does the existence of such powers in every degree
force a field representation of the original matroid?

\begin{result}[Rank threshold]\label{th:boundary}
For a finite matroid of rank at most three, the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item It is representable over some commutative field.
\item It has full-rank ordinary symmetric powers in arbitrarily high degrees.
\item It has a compatible infinite sequence of such powers.
\end{enumerate}
For every $r\ge4$ there is a finite simple $3$-connected matroid
of rank $r$ satisfying \textup{(iii)} and failing \textup{(i)}.
\end{result}

\begin{result}[A rank-four obstruction]\label{th:obstruction}
There is a simple $3$-connected matroid $R$ on $27$ elements of rank four
with no representation over any field. It admits ordinary symmetric powers
in all degrees, obtained by multiplying a single list of linear forms
over a single division ring of characteristic two and dimension $64$
over its center.
\end{result}

\begin{result}[Finite certificate]\label{th:minors}
Every proper minor of $R$ is representable over $\FF_{2^{19}}$.
Consequently $R$ is an excluded minor both for representation over
some field and for representation over this particular field.
\end{result}

Theorems~\ref{th:boundary} and~\ref{th:obstruction} have
proofs independent of the finite certificates. Theorem~\ref{th:minors}
uses the explicit data of Section~\ref{sec:cert}.
We make no claim that $27$ is the minimum number of elements.

\paragraph{The question in tropical geometry.}
Anderson \cite[Theorem~1.4]{Anderson} proved that a tropical
linear space is the variety of a tropical ideal if and only if
its valuated matroid admits symmetric powers in every degree.
Remark~3.18 of the same paper asks whether this can occur
without a realization over a field.

\begin{corollary}\label{cor:tropical}
With the trivial valuation, the tropical linear space of $R$
is the variety of a tropical ideal but has no realization by
a linear space over a valued field. The same separation is
impossible for a trivially valued loopless matroid of rank at most three.
\end{corollary}
\begin{proof}
Assign value zero to bases and infinity to nonbases throughout
the sequence of Theorem~\ref{th:obstruction}. All the labelled
restriction maps preserve these valuations. Anderson's theorem
applies. A realization by a valued linear space would represent
$R$ over its underlying field. Conversely, forgetting valuations
on symmetric powers gives ordinary powers, so in rank at most
three Theorem~\ref{th:boundary} supplies a field representation.
The trivial valuation on that field gives the required realization.
\end{proof}

For the fan modulo the all-ones direction, Katz and Payne
\cite[Corollary~1.5]{KP} also rule out a tropical realization
of the matroid fan of $R$ with all maximal weights one. We
make no claim about realizing its support with different weights.

\paragraph{What the degree condition means.}
In degree four, $(ab)(cd)$ and $(ac)(bd)$ name the same
ordinary word. In a square of a square they may have distinct
labels. The characterization by successive squares in
\cite[Theorem~D]{Cui} implies that no square of $R$ can itself
admit arbitrarily long chains of successive squarings. We do
not use that characterization in proving the rank threshold.

The ordinary powers studied here go back to Lov\'asz and Mason
\cite{Lovasz,Mason}. We use Anderson's rank and restriction
conditions. Jackson and Tanigawa \cite[Theorems~2.1--2.3]{JT}
compare several systems of axioms. In particular a flat
condition on a quasi-power need not force the required rank
in degrees at least three. Even for field-representable
matroids, different choices of powers in one degree can lie
in separate components of the weak order
\cite[Theorem~1.1]{HWW}.

Several obstructions are visible already in degree two, including
the V\'amos matroid \cite{Nak} and rank-three excluded minors
of every size at least nine \cite[Theorem~1.1]{CuiExcluded}.
Other rank-three matroids have a square and no cube
\cite[Theorem~1.1]{CuiSquares}. For matroids of Latin squares,
the all-degree criterion was established in
\cite[Section~1.1]{CuiLatin}. Theorem~\ref{th:boundary}
removes the incidence assumptions on the rank-three input.
It concerns the existence of a representation of the underlying
matroid, without requiring a given sequence to arise from one
representation.

\paragraph{Proof outline.}
We first construct $R$. Three pairs of generators allow the linear
forms to commute while their entries satisfy a square identity that
violates its linear counterpart. Two labelled configurations, linked
by incidences, recover this discrepancy from the matroid alone.
The proposed field, its characteristic and all its coordinates are
initially arbitrary.

For the converse in rank three we separate two issues.
Section~\ref{sec:descent} starts with a square represented over
a division ring. Its rows may give different coordinates for the
same plane. We show that the relations shared between lines can
be normalized over commutative subfields, while the other relations
can be replaced by generic ones. Sections~\ref{sec:graph}--\ref{sec:extraction}
then show how to obtain such a square from abstract powers of
unbounded degree. We first reduce the ground set by reversing free
point placements. Two intersecting three-point lines supply
a lattice of basis monomials. Two projections of each required
point suffice to recover it by intersections in a graphic product.
No representation of the original high powers is assumed.

\section{Conventions and elementary facts}\label{sec:prelim}

A field is commutative. We use columns in right vector spaces over
a division ring. Matroid rank is denoted by $\rk$, and $\cl$ denotes
closure. A line has rank two and a plane has rank three.
We say two sets are \emph{skew} if their ranks add on taking the union.
For sets $A,B$ write
\[
 \lambda(A,B)=\rk A+\rk B-\rk(A\cup B),\qquad
 \rk(A\mid B)=\rk(A\cup B)-\rk B .
\]
The first quantity bounds the rank of the intersection of the
two closures, including in any extension. If $\rk(A\mid B)=\rk A$,
contraction of $B$ preserves all ranks in $\cl A$. This follows
by submodularity, since the rank lost by contraction is monotone
in the set being measured.

\begin{definition}[Ordinary powers, cf.\ {\cite[Definition~2.12]{Anderson}}]
For a loopless $M$ on $E$, let $\Sym^j E$ be the multisets of
size $j$, written multiplicatively. A power through degree $d$
consists of matroids $Q_j$ on $\Sym^j E$, $1\le j\le d$, with $Q_1=M$,
such that
\[
  \rk Q_j=\binom{r+j-1}{j},\qquad
  Q_j\mid m\Sym^i E\ \simeq\ Q_i
  \quad(1\le i\le j,\ m\in\Sym^{j-i}E).
\]
The isomorphism is the specified map $u\mapsto mu$. If $M$ has
loops, words containing a loop are loops and the restrictions
above use loopless multipliers. An infinite sequence has these
properties in all degrees.
\end{definition}

For every basis $B$ of $M$, the words on $B$ form a basis
in each degree. Indeed they span by replacing one letter at a
time using the degree-one restrictions, and their number is the
prescribed rank. This argument also shows that it suffices to
impose the full rank at the top degree and the labelled restrictions
there. Multiply a lower-degree word by a fixed word on $B$ to test
independence and intermediate restrictions. Rank zero is immediate.
For a restriction $M|X$ choose a basis of $X$ and extend it to a
basis of $M$. Its degree-$j$ words span the restricted power and
are independent. Thus every restriction inherits the full-rank
condition. For a finite $M$ there are finitely many possible labelled
prefixes of each given length. Arbitrarily long prefixes therefore
give an infinite compatible sequence by successively retaining a
prefix with unbounded continuations.

\begin{lemma}[Commuting forms]\label{lem:forms}
Let $D$ be a division ring and let $v_x\in D^r$ be nonzero columns
spanning on the right. In the polynomial ring over $D$ in central
variables $t_1,\ldots,t_r$, suppose that the forms
$\ell_x=\sum_i t_i(v_x)_i$ commute pairwise. Then the coefficient
columns of their products represent a compatible sequence of
ordinary symmetric powers of the column matroid.
\end{lemma}
\begin{proof}
A nonzero polynomial has an injective left multiplication map
by the leading monomial test. This map is right $D$-linear.
Commutativity among the forms gives well-defined columns on
unordered words, and left multiplication gives the restriction
rule. For the rank, express $t_i=\sum_x\ell_x d_{xi}$.
For a central monomial $m$ of degree $j-1$,
\[
            t_i m=\sum_x \ell_x m d_{xi}.
\]
Expanding $m$ by induction on $j$ proves that the products span
the homogeneous component. Its right dimension is the desired
binomial coefficient.
\end{proof}

This gives the implication \textup{(i)} to \textup{(iii)} of
Theorem~\ref{th:boundary}. The commutation condition is the
transpose convention for a Manin matrix
\cite[Definition~1 and Proposition~1]{CFR}. We use only
the elementary multiplication argument above.

\section{Three commuting forms in four variables}
\label{sec:algebra}

\subsection{The parameters}

Let $s,T,B,E_0,F_0$ be algebraically independent over
$\FF_2$ and write $k'=\FF_2(s,T,B,E_0,F_0)$. Put
\begin{equation}\label{eq:parameters}
 \begin{aligned}
             w&=1+s,&\beta&=w/s,& A&=B/s,\\
             D_0&=w^3 B/s,& E&=E_0 B,& F&=F_0 B.
 \end{aligned}
\end{equation}
The elements $s,\beta,w$ are distinct, nonzero and
different from one. Since $w=s\beta$,
\begin{equation}\label{eq:cubic}
             B(t+s)(t+\beta)(t+w)
                    =Bt^3+At^2+D_0t+w^2B .
\end{equation}
Take the $k'$-algebra with generators $a,d,b,u,e,f$,
squares
\begin{equation}\label{eq:squares}
      a^2=A,\quad d^2=D_0,\quad b^2=B,\quad u^2=wT,\quad
      e^2=E,\quad f^2=F
\end{equation}
and brackets
\begin{equation}\label{eq:brackets}
                         [a,d]=[b,u]=[e,f]=T .
\end{equation}
Here $[x,y]=xy-yx$. All other brackets of distinct letters vanish.

For each pair of generators with squares $P,Q$ and
bracket $T$ take the two matrices
\[
         \begin{pmatrix}\sqrt P&1\\0&\sqrt P\end{pmatrix},
         \qquad
         \begin{pmatrix}\sqrt Q&0\\T&\sqrt Q\end{pmatrix}
\]
over an extension containing these roots. Each pair has the prescribed squares and bracket. The matrices, their
product, and the identity span the full two-by-two
matrix algebra. Taking the tensor product of the three
pairs proves independence of the $64$ ordered squarefree
words, which span by the relations. The center is $k'$
since the algebra splits to a full matrix algebra of
degree eight. Write $D'$ for the resulting algebra.
\begin{lemma}[A noncommutative leading algebra]\label{lem:division}
The algebra $D'$ is a division ring.
\end{lemma}
\begin{proof}
Take $v=d+w(a+b)$. The relevant relations are
\[
       u^2=v^2=[u,v]=wT,\qquad
       [a,v]=[b,u]=[e,f]=T .
\]
All other brackets of distinct letters among $a,b,e,f,u,v$
vanish. For the square of $v$ use
$D_0+w^2(A+B)+wT=wT$. The new ordered squarefree words
span by these relations, hence are a basis by dimension.

Use twice the degree in $B$ on the ground field, holding
$s,T,E_0,F_0$ fixed. Give $a,b,e,f$ weight one and
$u,v$ weight zero. The surviving commutator at the highest
weight is $[u,v]=wT$. The leading algebra used to read
these words contains the commuting field
\[
           K=k'(\sqrt A,\sqrt B,\sqrt E,\sqrt F).
\]
This has degree $16$ over $k'$ since $A,B,E,F,T$ are
independent rational parameters and generate $k'$.
It is a rational function field in the four displayed
roots and $T$. The remaining two letters commute with
this field at the leading level. Set $H=wT$ and use
$u^2=v^2=[u,v]=H$ over $K$.

For clarity we verify division in this last algebra
directly. The element $j=uv/H$ satisfies
\[
                 j^2+j=1,\qquad u j u^{-1}=j+1 .
\]
The polynomial $t^2+t+1$ is irreducible over $K$:
a root in a purely transcendental field over $\FF_2$
would be in $\FF_2$, by successively removing independent
variables. Thus $K(j)$ is the quadratic constant extension
and the algebra has basis $1,u$ on the left over $K(j)$.
Equivalently it is the two-term algebra with
$u\lambda=\bar\lambda u$, where the bar fixes $K$ and
sends $j$ to $j+1$, and $u^2=H$. These rules satisfy
associativity and recover $v=u j$. The four words
$1,u,v,uv$ are independent over $K$ in this algebra.

For $\lambda+\mu u$ the product with
$\bar\lambda+\mu u$ in either order is
\[
                  \lambda\bar\lambda+H\mu\bar\mu .
\]
The order of vanishing at $T=0$ of any nonzero norm
$\lambda\bar\lambda$ is even because the conjugation
fixes $T$ and acts on the coefficient field. The order
of $H$ is one, since $w=1+B/A$ is independent of $T$.
The two terms cannot cancel if both are nonzero. Thus
every nonzero element has an inverse.

More explicitly, give a rational function $P(B)/Q(B)$ the
weight $2(\deg_B P-\deg_B Q)$, with leading term
\[
       \frac{\operatorname{lc}_B P}{\operatorname{lc}_B Q}
                       B^{\deg_B P-\deg_B Q}.
\]
In the expansion in the new ordered words take the maximum
of the total weights (coefficient plus word). Send just those
terms to the leading algebra, using the displayed leading
terms of their coefficients, the four square roots for
$a,b,e,f$, and the two remaining generators in order.
The $16\cdot4$ squarefree leading words are independent
over $k'$, so the leading element is nonzero. In a product
the leading terms give exactly their product in the
leading algebra. The scalar brackets of positive total
weight give lower terms, and the bracket of the two
zero-weight letters was retained. Hence the product is
nonzero. Finite dimensionality finishes the proof.
\end{proof}

\subsection{A square identity without a linear identity}

Put $c=w b+u$. Then
\[
                [b,c]=T,\qquad
                c^2=w^2B+wT+wT=w^2B,\qquad
                c+w b=u\ne0 .
\]
In a field of this characteristic the last two
conditions are incompatible. The aim is to encode this incompatibility by rank conditions alone.

Take the coordinate units in the order $g,h,p,q$.
The three columns of interest are
\begin{equation}\label{eq:array}
        [X\ Y\ Z]=
       \begin{pmatrix}
       e&a&b\\
       a+f&b&0\\
       0&c&d+e\\
       c&d&f
       \end{pmatrix}.
\end{equation}
In central variables $t_1,\dots,t_4$ put
$\ell_L=\sum_i t_i L_i$ for each column $L$. The forms
$\ell_X,\ell_Y,\ell_Z$ commute. Their coefficient lists in
the ordered letters $a,d,b,u,e,f$ are as follows after
substituting $c=w b+u$:
\[
 \begin{array}{c|rrrrrr}
       &a&d&b&u&e&f\\ \midrule
 X&t_2&0&w t_4&t_4&t_1&t_2\\
 Y&t_1&t_4&t_2+w t_3&t_3&0&0\\
 Z&0&t_3&t_1&0&t_3&t_4
 \end{array}
\]
For two lists their commutator is $T$ times the sum of
the three two-by-two determinants on successive pairs.
These sums are
\[
    t_2t_4+w t_4t_3+t_4(t_2+w t_3),\qquad
    t_2t_3+t_4t_1+t_1t_4+t_2t_3,\qquad
    t_1t_3+t_3t_1 ,
\]
all zero.

\section{A configuration on twenty-seven points}\label{sec:configuration}

We work over $D'$ from Lemma~\ref{lem:division}. Write
$g,h,p,q$ for the coordinate columns, in this order, and keep
$X,Y,Z$ from \eqref{eq:array}. The coordinate columns are auxiliary and are not included in the ground set. We use the
set of parameters $\mathcal S=\{s,\beta,w\}$ from \eqref{eq:parameters}.

\subsection{The list of columns}

The first thirteen columns are central. For $x\in\mathcal S$ set
\[
 B_x=g+xq,\qquad P_x=g+xp,\qquad H_x=h+xq.
\]
Write $\cB,\cP,\cH$ for the three corresponding triples.
For two distinct parameters $x,y\in\mathcal S$ put
\begin{equation}\label{eq:shared}
 W_{xy}=(1+x+y,1,xy,x+y+xy)^{\mathsf T},\qquad
 (M,I,N)=(W_{s\beta},W_{sw},W_{\beta w}).
\end{equation}
The last central column is $J=h+p$. The second group is the
following set $\mathcal E$ of twelve columns in a plane:
\begin{equation}\label{eq:plane}
\begin{gathered}
 X,\quad Y,\quad Z,\quad R_1=X+Y+Z,\quad
 C=X+\beta Y+\beta Z,\quad D_*=X+Y+sZ,\\
 Q_x=X+xZ,\qquad R_x=X+xY+x^2 Z \qquad(x\in\mathcal S).
\end{gathered}
\end{equation}
The last two columns connect the two configurations:
\[
                 U=g+X,\qquad V=q+Z .
\]
Let $R$ be the right column matroid of these $13+12+2$ columns.
The four central columns $P_s,P_\beta,H_s,H_\beta$ form a basis.
All columns are central combinations of the coordinate columns
and $X,Y,Z$. Their forms commute, so Lemma~\ref{lem:forms}
already gives every power of $R$ over $D'$.

\begin{lemma}\label{lem:geometry}
The matroid $R$ is simple and $3$-connected. The plane of $\mathcal E$
has basis $X,Y,Z$.
\end{lemma}
\begin{proof}
The columns $g,q,X,Z$ are independent by their two remaining
coordinates $a+f$ and $d+e$. If $Y=X\alpha+Z\gamma$, the $h,p$
coordinates would give
\[
     \alpha=(a+f)b/(A+F),\qquad \gamma=(d+e)c/(D_0+E).
\]
In the $g$ coordinate the right side of $a=e\alpha+b\gamma$
has a nonzero coefficient of the ordered squarefree word $abe$.
Only $eab/(A+F)$ contributes. This contradicts the independence
of the squarefree words.

The central labels are distinct by their supports and normalized
entries. In the plane with basis $X,Y,Z$, the line $XZ$ has five
distinct marked directions. In the affine chart $Xx+Y+Zz$
the other seven points have coordinates
\begin{equation}\label{eq:affine}
 \begin{array}{c|ccccccc}
    &Y&C&D_*&R_1&R_s&R_\beta&R_w\\\midrule
    x&0&1/\beta&1&1&1/s&1/\beta&1/w\\
    z&0&1&s&1&s&\beta&w .
 \end{array}
\end{equation}
For central $x,y,z$ not all zero, the vector $W=Xx+Yy+Zz$
has nonzero first entry $ex+ay+bz$. If $W$ were parallel to a
central point, its second entry $(a+f)x+by$ would be a central
multiple of the first. Comparison at $f$ and then at $a,b$
forces $x=y=0$. But the first and third entries of $Z$ are
not centrally proportional. The same test on $U,V$ rules out
parallelism to a central point. Parallelism of $W$ to $U$
would force $yc+z(d+e)=0$, hence $y=z=0$, and $X$ is not
parallel to $U$. Parallelism to $V$ forces $x=y=0$ using the
second entry. Finally $U,V$ are independent by the basis
$g,q,X,Z$.

The plane $\Pi=\cl\mathcal E$ cannot have its marked points
covered by two lines. One line would have to contain all of $XZ$,
and $Y,C,D_*$ are independent off $XZ$ since $s\ne\beta$.
Neither of the skew lines spanned by $\cP,\cH$ lies in $\Pi$.
Indeed $Z$ belongs to $\langle g,p,q\rangle$ but not
$\langle g,p\rangle$, and $X$ is outside $\langle g,p,q\rangle$.
Likewise $X$ is in $\langle g,h,q\rangle$ but not
$\langle h,q\rangle$, and $Z$ is outside $\langle g,h,q\rangle$.
Thus at least two marks of each of $\cP,\cH$ are outside $\Pi$.

A plane and a line cannot cover $R$. If the proposed plane differs
from $\Pi$, it meets $\Pi$ in at most a line, contrary to the
preceding two-line test. If it is $\Pi$, the two pairs outside
it span rank four. In a simple rank-four matroid any two parts
of size at least two with rank sum at most five would give such
a cover. A coloop would do so as well. This proves the lemma.
\end{proof}

\subsection{Recovering the two frames over an unknown field}

Suppose that a commutative field $K$ represents $R$. In the following
argument a label also denotes a chosen representative in this new
model. We shall justify each normalization from incidences.
The three lines $\cP,\cB,\cH$ have successive intersections $g,q$
and $\cP,\cH$ are skew. These assertions follow from the ranks of
their unions. No member of one triple lies on either other line.
The plane through $J,\cH$ meets $\cP$ in $p$, and the plane
through $J,\cP$ meets $\cH$ in $h$. Here $p\ne g$ and $h\ne q$,
since $J$ is outside both planes spanned by $\cB,\cP$ and by
$\cB,\cH$. These are ranks of marked sets, directly verified
in the given coordinates. The four recovered points form a
basis and the two planes through $J$ intersect in $hp$.
Normalize $J=h+p$.

Write $s,\beta,w$ temporarily for three \emph{unknown} distinct
nonzero field elements. On the three lines we can write
\[
          B_t=g+tq,\qquad P_t=g+p_t p,\qquad H_t=h+h_t q
                  \qquad(t=s,\beta,w).
\]
In the original model, for each label $t$,
\[
         \rk(J,\cH,P_t)=\rk(J,\cP,H_t)=4.
\]
These ranks exclude $P_t=p$ and $H_t=h$. Together with
the incidences of the three lines, they keep every mark
off both endpoints of its line. Thus all the parameters
above are finite and nonzero. The incidences $I\in(J,\cH)$,
$N\in(J,\cP)$ and $I,N\notin(\cB,\cP)$ give
\[
        I=(0,1,k,i)^{\mathsf T},\qquad N=(n,1,l,0)^{\mathsf T}.
\]
In the original coordinates $i=1+k$ and $n=1+l$ in characteristic
two. In particular the four-sets
\[
          \{J,B_t,P_t,I\},\qquad \{J,B_t,H_t,N\}
\]
are coplanar for all three $t$. Keeping the signs in $K$, these
incidences say
\begin{equation}\label{eq:normal}
          i p_t=t(1-k),\qquad h_t(l-1)=nt .
\end{equation}
Indeed $I-J$ is a multiple of $B_t-P_t$, and $N-lJ$ lies in
the span of $B_t,H_t$. All four factors $i,1-k,n,l-1$ are
nonzero by distinctness from $J$ and \eqref{eq:normal}.
Put $\lambda=(1-k)/i$ and $\mu=n/(l-1)$. Replace $h,p$ by
$\lambda h,\lambda p$ and $g$ by $\lambda\mu g$, keeping $q$
fixed. The three parameter lists now agree, each new parameter
being $\lambda\mu t$. Using the same names after rescaling gives
\[
               p_t=h_t=t,\qquad i=1-k,\qquad n=l-1 .
\]
Finally $J,B_w,P_\beta,H_s$ are coplanar in the original model
because $w=s\beta$. This forces the same relation in $K$:
$wq-\beta p$ and $p-sq$ must be proportional. Thus
\begin{equation}\label{eq:wprod}
              w=s\beta,\qquad s\ne1,\quad\beta\ne1 .
\end{equation}

\subsection{Determining the characteristic}

The two planes $(\cB,X)$ and $(\cP,X)$ meet in $gX$.
They are distinct because $X$ is outside $(\cB,\cP)$.
Both contain $U$, which is off $\cB$ and distinct from $X$.
The same argument with $(\cB,Z)$ and $(\cH,Z)$ puts $V$ on
$qZ$. These facts are read off from the original columns.
We can therefore scale to obtain
\[
                  U=g+X,\qquad V=q+Z .
\]
Since $g,q,X,Z$ are independent, the plane $(B_t,U,V)$ meets
$XZ$ precisely at $U+tV-B_t=X+tZ$. The ranks identifying
this intersection with $Q_t$ hold in the original model. Thus
the three slopes on $XZ$ have the same parameters as the marks
on the central lines, even before we know the characteristic.

In the plane spanned by $X,Y,Z$, use again the affine chart
$Xx+Y+Zz$. The points $X,Z$ give the horizontal and vertical
directions, and $Q_t$ gives slope $t$. Scale $Y$ so that
$R_1=(1,y)$ with $y\ne0$, using the fact that $R_1$ is on
none of the three sides of the reference triangle.
The following twelve triples are collinear, by
\eqref{eq:affine} in the original model:
\begin{equation}\label{eq:twelve}
\begin{array}{llll}
 C R_1 X & C R_\beta Z & C Q_\beta Y & C Q_s R_w\\
 D_* R_1 Z & D_* R_s X & D_* Q_s Y & D_* Q_\beta R_w\\
 R_1 Q_s R_s & R_1 Q_\beta R_\beta & R_1 Q_w R_w & R_s Q_w R_\beta .
\end{array}
\end{equation}
The horizontal, vertical and slope constraints give
\[
 C=(y/\beta,y),\quad D_*=(1,s),\quad
 R_s=(2-y/s,s),\quad R_\beta=(y/\beta,2y-\beta).
\]
If $R_w=(u_0,L)$, then
\[
 L=y+w(u_0-1)=y+s(u_0-y/\beta)=s+\beta(u_0-1).
\]
Using $w=s\beta$ from \eqref{eq:wprod}, these equations become
\[
 \beta(\beta-1)(u_0-1)=\beta-y,\qquad
 \beta(s-1)(u_0-1)=s-y .
\]
Subtract and use $s\ne\beta$ to obtain $\beta(u_0-1)=1$ and
$y=1$. The last triple of \eqref{eq:twelve} now gives
\[
 2-\beta-s=s\beta(1/\beta-2+1/s),
 \qquad\text{or equivalently}\qquad 2(s-1)(\beta-1)=0.
\]
Neither factor after $2$ vanishes. Thus $K$ has characteristic two.

\subsection{Recovering a polynomial identity}

In the normalized coordinates the three independent marks $J,I,N$
span the kernel of $(1,1,1,1)$, since $i=1+k\ne0$ and $n=1+l\ne0$.
Both $M$ and $R_1$ lie on this plane by their original incidences.
For distinct $x,y\in\mathcal S$ the mark named $W_{xy}$ also
lies in $(B_x,P_y,H_y)$ and $(B_y,P_x,H_x)$, as is verified in
\eqref{eq:shared}. The three plane rows are
\[
 (1,1,1,1),\qquad (x,y,x/y,1),\qquad(y,x,y/x,1).
\]
Their determinant on coordinates $g,h,q$ equals $(x+y)^2$.
The vector in \eqref{eq:shared} satisfies all three equations
and hence recovers the mark uniquely. In particular the zero
$g$-entry of $I=W_{sw}$ forces $w=1+s$. It follows that
$R_w=(1+1/\beta,1+s)=(1/w,w)$ in the affine chart.
Together with the other recovered points, this proves
\begin{equation}\label{eq:conic}
                R_t=X+tY+t^2Z \qquad(t=1,s,\beta,w)
\end{equation}
up to projective scaling. The four parameters are now distinct
and nonzero.

Put $v(t)=(t^2,t^3,1,t)$. Then
$v(t)W_{xy}=(t+1)(t+x)(t+y)$. In particular the four kernels
have the following marked bases:
\begin{equation}\label{eq:four-kernels}
\begin{array}{c|cccc}
   t&1&s&\beta&w\\\midrule
   \text{basis}&J,I,N&B_s,M,I&B_\beta,M,N&B_w,I,N .
\end{array}
\end{equation}
Indeed, for $x,y,z$ the three parameters in any order,
$W_{xy}+W_{xz}=(y+z)(1,0,x,1+x)^{\mathsf T}$.
This vector and $B_x$ are independent with second entry zero,
while $W_{xy}$ has second entry one.

For $t\in\{1,s,\beta,w\}$ direct substitution in
\eqref{eq:array} gives $v(t)R_t=0$. We also have
$X_3=0$ and $Z_2=0$, witnessed by the planes of
$\cB,\cH$ and $\cB,\cP$,
respectively. Thus all six incidences hold in a field
model, by \eqref{eq:four-kernels}. In that model the
polynomial
\[
             (t^2,t^3,1,t)\big(X+tY+t^2 Z\big)
\]
has zero constant and degree-five coefficients. Dividing
by $t$ leaves degree at most three and the four distinct
nonzero roots $1,s,\beta,w$. All coefficients therefore
vanish. This gives
\[
  X_4=Y_3,\qquad X_1+Y_4+Z_3=0,\qquad
  X_2+Y_1+Z_4=0,\qquad Y_2=Z_1 .
\]
Consequently the proposed field columns have the shape
\eqref{eq:array}, for field entries now denoted by
$a,b,c,d,e,f$. No square identities on those field
entries have been assumed.

For $x\in\mathcal S$ take the two-row projection
\[
             \begin{pmatrix}x&0&1&0\\0&x&0&1\end{pmatrix}.
\]
Its kernel is spanned by $P_x,H_x$. The projected pair
$Y,Q_x$ in the original division-ring model is
\begin{equation}\label{eq:projection}
          \begin{pmatrix}\pi&x\eta\\ \eta&\pi\end{pmatrix},
          \qquad \pi=x a+c,\qquad \eta=x b+d .
\end{equation}
Here $[\pi,\eta]=xT+xT=0$. Moreover
\[
                    \pi^2+x\eta^2=x^2 A+w^2 B+x(x^2 B+D_0)=0
\]
by \eqref{eq:cubic}. Thus the columns are dependent,
as witnessed by multiplying them on the right by $\pi,\eta$
and adding. The factors are not both zero by the squarefree
basis. Each four-set $P_x,H_x,Y,Q_x$ is therefore dependent
in the matroid.

The recovered shape in a field model gives the same
projection formula \eqref{eq:projection} and hence
\[
                       (x a+c)^2+x(x b+d)^2=0
                                       \quad(x=s,\beta,w).
\]
Thus the field polynomial $b^2 t^3+a^2 t^2+d^2 t+c^2$
is a scalar multiple, possibly zero, of
$(t+s)(t+\beta)(t+w)$. Comparing constant and leading
coefficients and using $s\beta=w$ gives $c^2=w^2 b^2$.
It follows over a field of characteristic two that $c+w b=0$.

But $\cB$ together with $M$ spans the kernel of
$(0,w,1,0)$, since $M$ has second entry one and third
entry $s\beta=w$. In the actual division-ring model this
row has value $c+w b=u\ne0$ on $Y$. Thus the four-set
\[
                            B_s,\ B_\beta,\ M,\ Y
\]
is a basis, whereas the proposed field vectors make it
dependent.
This proves Theorem~\ref{th:obstruction}.

\begin{corollary}\label{cor:higher}
The negative assertion of Theorem~\ref{th:boundary} holds in
every rank $r\ge4$.
\end{corollary}
\begin{proof}
For $r>4$, put the columns of $R$ in the first four positions
of $(D')^r$. Adjoin $r-2$ central columns, one at a time,
each avoiding all proper right subspaces spanned by subsets
of the columns already present. Such a subspace cuts $(k')^r$
in a proper $k'$-subspace, because the coordinate units span
over $D'$. The center $k'$ is infinite. Thus for old and new
subsets $S,T$, respectively, the rank is
\[
                    \min\{r,\rk_R S+|T|\}.
\]
This formula gives simplicity and no coloops. For a partition
with both parts of size at least two, if neither spans, the
rank sum is at least $4+(r-2)=r+2$. If one spans, simplicity
gives the same bound. The forms still commute, so
Lemma~\ref{lem:forms} applies. The restriction $R$ rules out
a field representation.
\end{proof}

\section{Descent from a represented square}\label{sec:descent}

In this section the rows of a given square may provide mutually
different representations of the same rank-three matroid. The
data we transport are the dependencies \emph{among} the line
relations. A change of row is allowed to change the other relations.
The restriction to rank three enters when we recover the matroid
from its dependent triples.

\begin{theorem}[Descent of a represented square in rank three]
\label{th:descent}
Let $M$ be a finite rank-three matroid. If some ordinary
full-rank symmetric square of $M$ is representable over a
division ring $D$, then $M$ is representable over a commutative
field of the same characteristic as $D$.
\end{theorem}

The theorem does not require any higher member of a chain.
The representation over a field need only realize $M$. In
particular it does not have to agree with a specified
representation of any one of the rows of the given square.

\subsection{Relations in neighbouring rows}

We first work with a simple rank-three matroid. Use the
nontrivial lines $L$, namely the maximal rank-two flats with
at least three marks. In a division-ring representation of the
ordinary square choose a single representative $v_{xy}=v_{yx}$
for each labelled product. For $x$ fixed the columns $v_{xp}$
represent $M$, since the $x$-row has the prescribed restriction.
For a line $L$ write
\[
 R_L^x=\{r\in D^{E}:\ \operatorname{supp}r\subseteq L,\quad
                    \textstyle\sum_{p\in L} v_{xp}r_p=0\}.
\]
These are right subspaces with $\dim R_L^x=|L|-2$.
Here $D^E$ denotes column vectors with coordinates indexed
by the ground set. We use a graph on $E$ whose directed moves
are the triples
\[
                       x\longrightarrow y\quad\text{via }z
\]
on three distinct points of a nontrivial line $S$. The reverse
uses the same third point. Multiple choices of a move between
two points are allowed.

For a move $m=(x,y;z)$ and each $p\in E$ let $d_m(p)$ be the
unique nonzero right scalar such that
\begin{equation}\label{eq:shift}
                  v_{xp}-v_{yp}d_m(p)\in v_{zp}D.
\end{equation}
This exists since the three labels in the $p$-row are a triangle.
The remaining coefficient is also nonzero. Write $D_m$ for
the invertible diagonal operator on $D^E$ with entries $d_m(p)$,
acting on the left. The reverse move gives $D_m^{-1}$.
Transport along a walk means their composition, with the
last move's matrix on the left.

\begin{lemma}[Transport with one exception]\label{lem:one-move}
For $m=(x,y;z)$ on $S$ and every nontrivial line $L\ne S$,
\[
                            D_m R_L^x=R_L^y .
\]
\end{lemma}
\begin{proof}
Write $U_z$ for the span of the entire $z$-row, and similarly
for other letters. For $s\ne t$ we have
$U_s\cap U_t=v_{st}D$. Indeed, extend $s,t$ to a basis.
The two rows together contain five independent basis words and
share the product $st$, giving the equality by dimensions.

The products of the different lines $S,L$ have rank four.
Choose $s\in S\setminus L$ and a second point $t$ of $S$.
If $p,q$ form a basis of $L$, then $v_{ts},v_{tp},v_{tq}$
are independent in the $t$-row. Hence $v_{tp},v_{tq}$ remain
independent modulo $U_s$. Together with $v_{sp},v_{sq}$ they
give rank four. Substitution in each row and column shows that
any pair of bases of the two lines spans this product. In
particular the spans on $L$ of rows $y$ and $z$ meet in zero,
even when $S$ and $L$ share a marked point.

For $r\in R_L^x$ sum \eqref{eq:shift} with right
multipliers $r_p$. The vector $\sum_{p\in L}v_{yp}d_m(p)r_p$
is in the intersection just proved to be zero. This gives
the required inclusion, and equality follows by dimensions.
\end{proof}

There is no such assertion here for $L=S$. For instance, the
degree-two products of a single line have rank three and the
two row spans on it need not be disjoint. The next step is
what permits the use of all walks, including ones that
traverse a line whose data are being transported.

For each row define the right subspace of tuples
\[
 \mathcal D^x=\left\{(r_L)_L:\ r_L\in R_L^x,\quad
                                 \sum_L r_L=0\right\}.
\]
Denote its projection onto the position $L$ by
\begin{equation}\label{eq:shared-relations}
             I_L^x=R_L^x\cap\sum_{K\ne L}R_K^x,\qquad
             I^x=\sum_L I_L^x .
\end{equation}
We will call $I_L^x$ the shared part of the relations of $L$.
The intersections are with the sum of \emph{all} other lines.
Pairwise intersections alone would give no information in
a simple plane.

\begin{lemma}[Transport without exception]\label{lem:all-moves}
For every move $m=(x,y;z)$ the same diagonal operator applied
in every position carries $\mathcal D^x$ onto $\mathcal D^y$.
In particular
\[
                           D_m I_L^x=I_L^y
                                 \qquad\text{for every }L .
\]
\end{lemma}
\begin{proof}
If $(r_L)_L\in\mathcal D^x$, every $D_mr_L$ with $L\ne S$
is a relation in row $y$ by Lemma~\ref{lem:one-move}.
But
\[
                           D_m r_S=-\sum_{L\ne S}D_mr_L
\]
is then a relation in row $y$ too, and is supported on $S$
because the operator was diagonal. Thus it belongs to $R_S^y$.
The transformed tuple has sum zero. Use the reverse move for
the opposite inclusion and then project the tuple spaces.
\end{proof}

\subsection{Coefficients obtained from walks}

Work first in a connected component of the graph of moves, on
a set of points $E_0$. All nontrivial lines meeting this set are
contained in it. We restrict the spaces and coordinates above to
this component. Choose a point $x\in E_0$. In row $x$, the
transport of the representative at $p$ to the one at $q$ along
$m=(p,q;t)$ has coefficient $d_m(x)$, because
$v_{xp}=v_{px}$ and likewise at $q,t$. Define the division
subring
\[
                P_x\subseteq D
          \quad\text{generated by all }d_\ell(x)
               \text{ for closed walks }\ell\text{ based at }x ,
\]
where $d_\ell(x)$ is the $x$ entry of the diagonal product
$D_\ell$. Include the prime field. Choose a walk $\pi_p$ from
$x$ to each $p$, with $\pi_x$ empty, and put
\[
                   g_p=d_{\pi_p}(x),\qquad G=\operatorname{diag}(g_p).
\]

\begin{lemma}[A common ring for one row]\label{lem:walk-ring}
All the spaces $G^{-1}R_L^x$ have bases with entries in $P_x$.
So do the spaces $G^{-1} I_L^x$.
\end{lemma}
\begin{proof}
Normalize the $p$th representative in row $x$ to $v_{xp}g_p$.
For a move $m=(p,q;t)$ its coefficient becomes
\[
                           g_q^{-1}d_m(x)g_p .
\]
This is the $x$ entry for the closed walk $\pi_p$, followed by
$m$ and the reverse of $\pi_q$. Thus it is in $P_x$. The second
coefficient, that of the third point, is obtained by exchanging
$q,t$ in the move and belongs to the same ring. Consequently
each normalized triangle relation can be taken with all entries
in $P_x$. On a fixed line choose two basis marks. The triangle
relations to each other mark form a basis of the full space of
relations there. This proves the first assertion. The second
follows since sums and intersections of subspaces defined over
a division subring are defined over it: elimination over the
subring has the same pivots over the larger division ring.
\end{proof}

\subsection{Commutative coordinates on the shared parts}

For a right subspace $U\le D^{E_0}$ choose a set $J$ of
$\dim U$ coordinates such that projection to $J$ is an
isomorphism. Use the unique basis of $U$ whose submatrix
there is the identity. We call these the normalized columns
with pivots $J$. If $U$ is changed by an invertible diagonal
map with entries $h_p$, the same pivots work. The entry $a$
at $p$ in the column pivoting at $q$ changes to
\begin{equation}\label{eq:entry}
                              h_p a h_q^{-1}.
\end{equation}
Indeed apply the diagonal map to each column and rescale on
the right to restore the pivot one.

For the collection $(I_L^x)_L$ choose such pivots separately
for every $L$. Draw an undirected graph on $E_0$ with an edge
$pq$ for each nonzero entry off the pivot in any of these
columns, joining it to its pivot. The graph can have isolated
points. It is independent of the row $x$ in the component if
we keep the same pivot sets, by Lemma~\ref{lem:all-moves}
and \eqref{eq:entry}. In particular every normalized column
of every $I_L^x$ is supported on one connected component of
this new graph. The graph can be much less connected than
the original graph of moves.

\begin{lemma}[Central coordinates in a component]\label{lem:center}
There is a common diagonal change of coordinates on $D^{E_0}$
after which, in any one fixed reference row $x_0$, the normalized
columns of all $I_L^{x_0}$ supported on a given component
$J_0$ of the new graph have entries in a commutative subfield
$K_{J_0}$ of $D$. Different components may use different subfields.
\end{lemma}
\begin{proof}
First take $x\in J_0$ as the row. Apply Lemma~\ref{lem:walk-ring}.
All normalized columns of $G^{-1}I_L^x$ have entries in
$P_x$, again by elimination. On $J_0$ choose a spanning tree
of the new graph and one entry for each tree edge. By a
further diagonal change with entries in $P_x^\times$, equal
to one at $x$, make all the chosen entries one. The equations
for this change are given by \eqref{eq:entry} and can be
solved outwards from $x$. Take the identity outside $J_0$ for
this further change. Call the composite diagonal change $S$;
its entry at $x$ is one.

Every diagonal operator $S D_\ell S^{-1}$ for a closed walk
based at $x$ preserves each $S I_L^x$, by
Lemma~\ref{lem:all-moves}. Its entry at $x$ is $d_\ell(x)$.
By the uniqueness of normalized columns and \eqref{eq:entry}
a preserving diagonal operator must have equal entries at the
two ends of every chosen tree edge, since the coefficient there
is one. Thus throughout $J_0$ this operator has the constant
entry $d_\ell(x)$. Applying \eqref{eq:entry} again at every
other entry in that component shows that each such coefficient
commutes with $d_\ell(x)$ for all these walks. The coefficients
already belong to $P_x$, so they belong to its center, a
commutative field. This proves the assertion for this
component using row $x$.

To make the choices simultaneous, return to reference row
$x_0$. Choose in the original graph of moves a walk from $x_0$
to $x$ and first transport by its diagonal map. This takes
all $I_L^{x_0}$ to $I_L^x$. Use the resulting diagonal change
followed by $S$ only on $J_0$. The other coordinates cannot
affect the columns in this component by \eqref{eq:entry}.
Repeat independently for the other components, choosing
their own base points. The combined diagonal map has the
required property.
\end{proof}

The use of symmetry in this proof is precise. The $x$ entry
of a closed row transport reads a closed walk of coefficients
in row $x$ itself. For an arbitrary ordered tensor product
one would obtain a walk in the other factor, and centralizing
its coefficients would not give the conclusion that the
entries lie in the center of their own division subring.

\subsection{Completing the remaining relations}

Fix a reference row for $E_0$ and make the common diagonal change
of Lemma~\ref{lem:center} on all its relation spaces, writing the
changed spaces as $R_L,I_L$ and $I=\sum_L I_L$. For a relation change $r\mapsto Sr$ the row matrix changes by
right multiplication by $S^{-1}$, so the resulting relation
spaces still vanish in a representation of the original restriction.
For each $L$ write
\[
                          R_L=I_L\oplus J_L .
\]
A useful feature of the definition \eqref{eq:shared-relations} is
\begin{equation}\label{eq:direct-sum}
                     \sum_L R_L= I\ \oplus\ \bigoplus_L J_L .
\end{equation}
Indeed in an equality $\sum_L (i_L+j_L)=0$ with
$i_L\in I_L,j_L\in J_L$, each $i_L+j_L$ belongs to $I_L$
by definition. Hence all $j_L$ vanish. No independence among
the $I_L$ themselves is claimed.

Choose a basis of $I$ by taking independent columns from the
normalized lists of all its summands $I_L$. We can do this
separately within every component $J_0$ of Lemma~\ref{lem:center}.
All ranks of this list together with any unit coordinate columns
are sums of ranks within individual components. The same is
true if we start with the full list of normalized columns of all
the $I_L$ instead of this basis.

Use one commutative field $K$ of the characteristic of $D$
admitting embeddings of all the finitely many fields $K_{J_0}$
needed in these calculations. Such a field is obtained by
choosing transcendence bases over the prime field, using
disjoint sets of variables of the required cardinalities and
taking an algebraic closure. Each field then embeds over its
chosen transcendence basis. Alternatively one need only embed
the finitely generated subfields used by the actual entries.
Transfer the normalized columns component by component to
$K$. All the stated ranks with unit columns are unchanged,
since they are computed on separate coordinate sets by elimination
over the corresponding subfields. This step needs no commutation
between the different $K_{J_0}$ inside $D$.

For each basis column of every $J_L$ now use a new column
with separate independent commuting variables at all positions
of $L$ and zeros elsewhere. Call these the free columns,
and extend $K$ by all these variables. Together with the
transferred basis of $I$, let their span be $R$ over this
field. We record carefully why this generic choice preserves
all necessary independences.

\begin{lemma}[Independent completions]\label{lem:free}
Let $X\subseteq E_0$ be any independent set of the original
matroid. The transferred basis of $I$, all free columns and
the unit vectors on $X$ are independent over the extended field.
\end{lemma}
\begin{proof}
Over $D$, the original basis of $I$ and the chosen bases of
$J_L$ are independent by \eqref{eq:direct-sum}. They
remain so upon appending the unit vectors of $X$, since the
former columns are relations in the scaled reference row and
the images of those unit vectors are independent there.

Take one basis column of a $J_L$ and keep all the other columns
fixed. At least one of the unit vectors supported on $L$ can
replace this column while preserving independence. Otherwise
the entire coordinate space on $L$, containing the column, is
in the span of the rest. Repeat for each such basis column,
preserving independence at every step. The resulting list
involves only the basis of $I$ and unit vectors, so it is
independent after transfer to $K$. We have just exhibited a
specialization of all the free columns giving independence for
this $X$. Some square minor of the generic list is therefore
a nonzero polynomial. This works for every $X$ and all these
nonzero polynomials remain nonzero in the one field of rational
functions. There was no determinant calculation over $D$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:descent}]
Within $E_0$ take the images of the unit columns in the quotient
of the field coordinate space by $R$. By Lemma~\ref{lem:free}
they preserve all independent sets. On each nontrivial line
$L$, the transferred $I_L$ together with the free columns
for $J_L$ supply $|L|-2$ independent relations supported on
$L$. Indeed the transferred $I_L$ is contained in the transferred
span $I$ with its correct dimension, and the free columns are
independent modulo that whole span. Thus every prescribed
dependent triple remains dependent.

Perform this construction on each component of the graph of
moves, using a single common field as above. An isolated point
needs no relations. Take the direct sum of the resulting
coordinate spaces. Any formerly independent set is still
independent, since its intersections with the components are
independent. Every dependent triple of the simple matroid is
in one of its nontrivial lines and is still dependent.
Apply a generic linear map to three coordinates over a final
purely transcendental extension. Every independent list of at
most three vectors remains independent, since one can choose
a linear map preserving any given such list and then use
nonvanishing of a minor as in Lemma~\ref{lem:free}. This gives
a rank-three representation with exactly the prescribed bases.

If the original matroid was not simple, restrict the represented
square first to a simplification. The ranks of its monomial
basis and all rows are unchanged. Restore each parallel class
by parallel columns and each loop by zero. Every construction
was in the characteristic of $D$.
\end{proof}

\section{Products with large complete graphs}\label{sec:graph}

We next give the criterion used to pass from abstract powers to
the hypothesis of Theorem~\ref{th:descent}. For a graph $G$,
write $M(G)$ for its cycle matroid and $G_s=M(K_{s+1})$. A
\emph{product} of matroids $N,L$ is a matroid on
$E(N)\times E(L)$ whose rank on each rectangle $A\times B$ is
$\rk_N(A)\rk_L(B)$. We use loopless factors. We call a copy of
$N$ at one element of $L$ a column, and a copy of $L$ a row.

It suffices to verify the labelled rows and columns and the
total rank $\rk(N)\rk(L)$. Indeed, two bases give a spanning
rectangle by substitution in rows and columns, hence a basis
of the product. For subsets use bases of the subsets and extend
them to bases of the factors. In particular the columns at
elements of an independent set of $L$ form a direct sum.

\subsection{Adding a point at all edges}

We state a version of the intersection argument that keeps a
specified point in one column. This is the private-triangle
construction of \cite[Theorem~2.5]{CuiTree}, using the intersection step of
\cite[Theorem~5.1]{BGL}. We include the argument because the
unused points of a prescribed square have to survive many applications.

\begin{lemma}\label{lem:private}
Let $G$ be a finite simple graph with connected cycle matroid and
at least three edges. To each edge $e$ add a new private vertex
and the two edges $a_e,b_e$ from it to the ends of $e$, obtaining $G'$.
Suppose there is a product of $N$ with $M(G')$, possibly as a
restriction of a larger matroid. Let $A,B\subseteq E(N)$ satisfy
$\lambda(A,B)=1$.

There is a minor with a product of $M(G)$ and an extension
of $N$ by a nonloop in $\cl A\cap\cl B$. It preserves the
old columns on $G$ and all other points retained in their span.
If an additional nonloop satisfying the two closure conditions is prescribed
on one old column in the ambient matroid, the new label there
may be taken to be this very point.
\end{lemma}
\begin{proof}
Use a subscript to specify a column. Extend a basis of $B$
by $J\subset A$ to a basis of $A\cup B$. Since $|J|=\rk A-1$,
take $y\in A\setminus\cl J$. Contract
\[
                   F=\bigcup_{e\in E(G)}(J_{a_e}\cup B_{b_e})
\]
and mark $y_{a_e}$ as the new label at $e$.

The rank of $F$ is at most $\sum_e (|J|+\rk B)$. Even modulo
the entire old product it has this rank. Indeed the two arms
at a private vertex become parallel label by label, and one
arm per vertex extends any spanning forest of $G$ to a forest.
On that arm $J\cup B$ has rank $|J|+\rk B$. Thus $F$ is skew
to the old product. Each mark survives the contraction at its
own vertex by the direct sum of the two arm columns. All other
contractions together are skew even to this private triangle
and the old product, by the same forest argument.

Modulo $F$, the set $B_e$ spans $B_{a_e}$, which together
with the contracted $J_{a_e}$ spans the mark. Also $A_e$
spans $J_{b_e}$, then $y_{b_e}$ using the contracted $B_{b_e}$,
and finally $y_{a_e}$ by the triangle in row $y$. On a column
with a prescribed nonloop, the two closures have intersection
of rank at most one, so the mark is parallel to that nonloop.

On any edge set of graphic rank $t$, the new marks lie in the
intersection of the two spans obtained with labels in $A$ and
in $B$. The rank of this intersection is at most
$t\lambda(A,B)=t$. The marks on a forest of size $t$ are
independent, each lying in its own column of a direct sum.
This proves the new row is graphic.

For a cycle and any subset of the enlarged label set, the rank
on this subset times the cycle is the sum of its ranks on the
columns of the cycle with any one column omitted. This follows
from the row circuits and the direct sum on the remaining forest.
Comparing omissions gives identical labelled column matroids
around each cycle and hence throughout $G$ by connectivity.
Total rank is unchanged, which proves the product assertion.
\end{proof}

\subsection{The graphic criterion in rank at least four}

\begin{proposition}[{\cite[Theorem~A(i)]{Cui}}, special case]\label{prop:graphic}
Let $N$ be a finite connected matroid of rank at least four.
If it admits products with $G_s$ for unbounded $s$, then it is
representable over a division ring.
\end{proposition}
\begin{proof}
We give the fixed-rank argument. Simplify $N$ and call the
product property in the statement admissibility. For a pair
$A,B$ with $\lambda(A,B)=1$, take $G=K_{t+1}$, $t\ge2$.
One can restrict a sufficiently large clique to the expanded
graph $G'$ of Lemma~\ref{lem:private}. This supplies an extension
by an intersection point admitting a product with $G_t$.
There are only finitely many labelled one-point extensions.
One of them therefore occurs for unbounded $t$. It stays
connected, since the new point is a nonloop in the span of
a connected matroid. If the point is parallel to an old point,
the latter is already a witness and we keep the simplification.

Start at $N$ and at each stage treat every pair of subsets of
the preceding finite stage of overlap one, in turn. Each stage
is simple, connected and admissible, of the original rank.
In their union, the rank of any finite set is fixed as soon
as the set appears. Every finite pair with overlap one now
has a point in the intersection of its closures.

Two distinct coplanar lines meet by applying this property to
generating pairs. Every line contains a third point. Indeed
two of its points $p,q$ belong to a common circuit in some
finite stage by connectivity. The pair $\{p,q\}$ and the
rest of that circuit have overlap one, and neither $p$ nor
$q$ lies in the closure of the rest. These properties imply
the projective incidence axioms, including the Veblen axiom.

To see that incidence span equals matroid closure, take
$p\notin\cl A$ and
$x\in\cl(A\cup\{p\})\setminus(\cl A\cup\{p\})$. The sets
$A$ and $\{p,x\}$ have overlap one, so the line $px$ meets
$\cl A$. Induction on the size of a basis now gives the
equality, since closure contains the line on any pair of
its points. The projective dimension is $\rk N-1\ge3$.
The Veblen--Young theorem \cite[Proposition~2.10]{BGL}
identifies this space with the projectivization of a vector
space over a division ring. Restrict back to $N$ and restore
any parallel labels.
\end{proof}

\section{From a pair of triangles to a lattice}\label{sec:lattice}

\subsection{Reducing to points on two long lines}

In a simple matroid call a line \emph{long} if it contains at
least three elements. In a finite simple rank-three matroid
repeatedly delete any point lying on at most one long line
of the current restriction. We call the remaining restriction
$M_0$. The order of these deletions will not matter.

\begin{lemma}\label{lem:prune}
If $M_0$ is empty or representable over a field, then the
original matroid is representable over a field. If nonempty,
$M_0$ is connected of rank three and has the following property.
There is a basis $B=\{a,b,c\}$ and there are triangles $acf,bcg$.
For $H=\cl_{M_0}\{f,g\}$ and $P=E(M_0)\setminus H$, one has
$B\subseteq P$. Each $h\in H$ lies on a line other than $H$
with at least two points of $P$.
\end{lemma}
\begin{proof}
Work in a projective plane over an infinite extension of a
representing field, starting over any infinite field when
the restriction is empty. Put back the points in reverse order.
A point on no prescribed long line can avoid all old joins and
old points. For a point on one prescribed long line, its old
points already determine the line. Choose a new point of it
away from the finitely many old points and intersections with
other old joins. This recovers exactly the dependent triples.
Simplicity and rank at most three suffice for this test.

A nonempty remainder cannot have rank below three. A disconnected
simple rank-three matroid has at most one long line. Take two
distinct long lines through $c$ and two further points $a,f$ and
$b,g$ on them respectively. Neither line can contain both $f,g$.
Hence none of $a,b,c$ is on $H$. Every $h\in H$ has a long line
other than $H$, whose other points are outside $H$.
\end{proof}

In the rest of the construction write $M$ for this nonempty
remainder. Suppose a particular square $Q$ of $M$ occurs in
powers of unbounded degree. Such a choice is possible by
finiteness. We will recover products of this \emph{same} $Q$
with all the $G_s$. We need only the following six basis
positions and the six edges joining neighbors in Figure~\ref{fig:words}.
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.9cm,y=1.02cm,wordnode/.style={fill=white,inner sep=1.2pt},
edgelabel/.style={fill=white,inner sep=1.7pt,font=\small}]
\draw[mrink,thick] (0,0)--node[edgelabel]{$fc$}(1,0)--node[edgelabel]{$fa$}(2,0)
 (0,1)--node[edgelabel]{$fb$}(1,1);
\draw[copper,thick] (0,0)--node[edgelabel]{$gc$}(0,1)--node[edgelabel]{$gb$}(0,2)
 (1,0)--node[edgelabel]{$ga$}(1,1);
\foreach \i/\j/\v in {0/0/c^2,1/0/ac,2/0/a^2,0/1/bc,1/1/ab,0/2/b^2}
 \node[wordnode] at (\i,\j) {$\v$};
\node[wordnode,draw,thin,rounded corners=1pt] at (.5,.5) {\small$fg$};
\node[anchor=west] at (2.55,1.32)
 {\small$\{fc,fb,fg\}\quad\text{is a triangle}$};
\node[anchor=west] at (2.55,.68)
 {\small$\{gc,ga,fg\}\quad\text{is a triangle}$};
\end{tikzpicture}
\caption{The six basis words of a square. Each edge label
forms a triangle with its endpoints. The label $fg$ in the
unique complete cell gives two further triangles.}
\label{fig:words}
\end{figure}

The horizontal edges are the labels $fB$ and the vertical edges
are $gB$. The proof will make many copies of these six positions,
then restore the remaining points of $Q$ by intersections.

\subsection{The array inside a power}

In a sufficiently high degree take a word $T=a^u b^v c^w$ of
degree two less than that degree. Within an arbitrarily large
finite rectangle around the origin, use the vertices
\begin{equation}\label{eq:grid}
          p_{ij}=Tc^2(a/c)^i(b/c)^j\qquad(i,j\in\ZZ).
\end{equation}
Fractions mean shifts of exponents. Choose $u,v,w$ large enough
for all words in the chosen window. The vertices are distinct
members of the word basis. A horizontal edge to the right is
$p_{ij}f/c$, a vertical edge upwards is $p_{ij}g/c$, and the
interior label of the unit cell with lower left corner $(i,j)$
is $p_{ij}fg/c^2$. Each edge forms a triangle with its ends.
The cell label forms a triangle with the two horizontal edges
and one with the two vertical edges. All these claims follow by
multiplying $acf$ or $bcg$ by a fixed word.

The six vertices at $i,j\ge0$, $i+j\le2$, form the basis
$T\Sym^2 B$ of the copy $TQ$ at the origin, called the root.
Thus preserving these six independent vertices under contraction
preserves the entire root square in their span.

\subsection{Arrays with a common vertex}

For a finite simple graph $L$ let $L^+$ mean the graph
obtained by adding an apex $o$ and every edge from $o$ to a
vertex of $L$. Call the latter edges spokes. In an array the
label $p_v$ is the spoke at $v$, and $q_{vw}$ is the edge
between neighboring vertices $v,w$. A cell of a square lattice
has a further point $z$ satisfying the following rule. Its two
horizontal edges together with $z$ form a triangle, and so do
its two vertical edges together with $z$.

\begin{lemma}[Graphic arrays]\label{lem:graphic-array}
Suppose the spokes of a rectangle of lattice vertices are
independent, every neighbor edge forms a triangle with the two
corresponding spokes, and each unit cell has a point satisfying
the stated rule. Then the spokes and the neighbor edges carry
the cycle matroid of the graph with apex. The conclusion holds
also for a right triangular array cut from the rectangle by a
lattice diagonal, using the cells entirely contained in it.
\end{lemma}
\begin{proof}
Every tree spanning the graph with apex spans all spokes by
propagation along its edges. Hence forests are independent.
A unit cell has edge rank at most three by submodularity on
the two lines through $z$. Its four edges are therefore a
circuit. In a rectangle all horizontal edges and the leftmost
vertical column span the other vertical edges by these circuits.
The same argument works for a right triangle, after reflecting
the coordinates so the rows start on the left. This gives
rank at most the number of lattice vertices minus one on the
neighbor edges.

Any spanning tree on the lattice vertices now spans the neighbor
edges. Given a cycle avoiding the apex, extend the path obtained
by removing one edge to such a tree. Each extra edge enters
a new vertex and adds rank even in the presence of the removed
edge. Indeed its spoke triangle and independence of the spokes
put it outside the span of all earlier vertices. Subtracting
these increments proves dependence of the cycle. For a cycle
through the apex the dependence follows by propagating a
spoke around its path. This proves the graphic assertion.
\end{proof}
\subsection{A crossing inside four cells}

Figure~\ref{fig:crossing} illustrates the local construction. We work in
an arbitrary graph with apex so that the lemma can be repeated. In a
$3$ by $3$ square of lattice vertices denote the center by $v$
and the four neighbors in cyclic order by $a,b,c,d$. Denote the
four corner vertices by $w_{ab},w_{bc},w_{cd},w_{da}$ and the
four cell points by $z_{ab},z_{bc},z_{cd},z_{da}$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.62cm,y=1.22cm]
\foreach \k in {-1,0,1}{
 \draw[mrink,thick] (-1,\k)--(1,\k) (\k,-1)--(\k,1);}
\foreach \x/\y in {0/0,1/0,0/1,-1/0,0/-1}
 \fill[mrink] (\x,\y) circle(2.1pt);
\node[fill=white,inner sep=.9pt] at (.105,.14) {\small$v$};
\node[right] at (1,0) {$a$};
\node[above] at (0,1) {$b$};
\node[left] at (-1,0) {$c$};
\node[below] at (0,-1) {$d$};
\foreach \x/\y/\n in {1/1/ab,-1/1/bc,-1/-1/cd,1/-1/da}{
 \draw[thick] (\x-.055,\y-.075)--(\x+.055,\y+.075)
  (\x+.055,\y-.075)--(\x-.055,\y+.075);
 \fill[copper] (.5*\x,.5*\y+.12) circle(2.2pt);
 \node[copper] at (.5*\x,.5*\y-.12) {\small$z_{\n}$};}
\draw[-{Stealth},thick] (1.5,0)--(2.2,0);
\draw[mrink,very thick] (2.7,0)--(4.7,0);
\draw[white,line width=6pt] (3.7,-.36)--(3.7,.36);
\draw[copper,very thick] (3.7,-1)--(3.7,1);
\node[right] at (4.7,0) {$a$};
\node[left] at (2.7,0) {$c$};
\node[above] at (3.7,1) {$b$};
\node[below] at (3.7,-1) {$d$};
\end{tikzpicture}
\caption{Contract the four corner spokes and the four cell points.
The remaining graph identifies opposite ports in pairs, with
the two pairs separate.}
\label{fig:crossing}
\end{figure}

\begin{lemma}[Crossing]\label{lem:crossing}
Suppose an ambient matroid has a graphic restriction consisting
of the edges of a graph with apex, including the spokes at
all its vertices and all edges of the indicated square.
Suppose the four additional cell points satisfy the cell rule.
Contract the four corner spokes and all four cell points. On
the spokes and graph edges not incident with $v$ or a corner
vertex the result is exactly the graphic matroid obtained by
identifying $a$ with $c$ and $b$ with $d$. Loops and duplicate
edges in this description are allowed.
\end{lemma}

\begin{proof}
Write $O$ for the four corner spokes and $Z$ for the four
cell points. We first prove
\begin{equation}\label{eq:cross-rank}
          \rk(Z\mid O)=3,\qquad
          \text{any three points of $Z$ span $Z$ modulo $O$}.
\end{equation}
In the contraction by $Z$, opposite horizontal edges in each
cell are parallel or both loops, and the same holds for vertical
edges. Thus the two corresponding horizontal steps of the top
and bottom sides agree up to parallelism. The four corner
spokes have rank at most three in this contraction. To see this,
index the vertices $(i,j)$ with $0\le i,j\le2$. Starting
from the three corners $(0,0),(2,0),(0,2)$ add the temporary
spoke at $(1,0)$. The two horizontal steps on the bottom
row are now spanned. Use the top row to obtain the remaining
corner. The temporary spoke is independent over the four corners
modulo $Z$, since contracting all vertical edges kills $Z$ and
leaves three distinct independent column spokes. Exchange removes
the temporary spoke. This gives $\rk(O\cup Z)\le7$.

After contracting $O$, abbreviate each vertex name to its spoke
and write $e_i$ for edge $vi$ at a port $i$. Then
\begin{equation}\label{eq:cell-lines}
          z_{ij}\in\cl\{e_i,j\}\cap\cl\{e_j,i\}
                    \qquad(ij=ab,bc,cd,da).
\end{equation}
Each of the two relations is a triangle. Before the corner
contraction the corresponding opposite pair of edges is skew
to $O$, as those two edges and $O$ are a forest. The surviving
outer edge is now parallel to the appropriate spoke. Any three
cyclically consecutive cell points are independent. The first
is a nonloop, the next introduces a fresh port and the last
introduces the fourth port. Each introduction is independent
over the earlier spokes and $v$ by its triangle with the fresh
port and an old edge. This proves \eqref{eq:cross-rank}.

In the contraction by $O\cup Z$, relation~\eqref{eq:cell-lines}
identifies $a,c$ with $e_b$ up to parallelism and similarly
identifies $b,d$ with $e_a$. The center spoke is spanned by
$a,b$. If there were $n$ nonapex vertices initially, the
contraction removes seven ranks from their span. The retained
spokes after the two identifications have at most $n-7$ distinct
points and span that entire remaining space. Consequently the
distinct retained spokes are independent and the stated
parallelisms are nonzero.

It remains to verify graph circuits. Work after contracting
$O$, so the external graph still has its original graphic
ranks. Let $F$ be the edges of a simple cycle after the two
identifications, including a possible loop or two-edge cycle.
If $F$ was already dependent, there is nothing to show. Otherwise
it is a forest before the identifications, and we will prove
\begin{equation}\label{eq:loss}
                           \rk(Z\mid F)\le2.
\end{equation}
This gives the required loss of at least one in $F$ by
\eqref{eq:cross-rank}.

Split the two identified vertices on the cycle into their
original ports. Say a vertex splits the traversal if its two
incident ends on the cycle use different ports. At least one
does so, as $F$ was a forest. If exactly one does, say the
$a,c$ vertex, the result is a path from $a$ to $c$. At least
one of $b,d$, say $b$, is not on this path. In the graphic
quotient by $F$, $a,c$ represent the same vertex $X$ and $b$
a different vertex $Y$. If both identified vertices split the
traversal, the result consists of two paths, one connecting
$a$ to one of $b,d$ and the other connecting $c$ to the other
port. These paths are disjoint. Denote their two quotient
vertices by $X,Y$. In either case there are two different
cells whose unordered port pairs become the very same
$\{X,Y\}$. For the first case take $ab,bc$. For the second
take the two cells with ends in different components.

In this quotient the center $v$ is still an isolated vertex
with respect to $F$. If neither $X$ nor $Y$ is the apex, then
$v,X,Y$ are independent spokes. The two lines
$\cl\{e_X,Y\}$ and $\cl\{e_Y,X\}$ together have rank three
by the graphic restriction. Their intersection has rank at
most one. Here $e_X,e_Y$ denote the respective edges to $v$,
with duplicates parallel. If one of $X,Y$ is the apex,
one of the two spans already has rank at most one. By
\eqref{eq:cell-lines} the two indicated cell labels therefore have
joint rank at most one. Any three of $Z$ spanned the four
before the further contraction by $F$, so choosing a triple
containing this pair proves \eqref{eq:loss}.

Finally, every nonloop edge between distinct retained vertices
still gives its spoke triangle. The closure relations persist,
and the two spokes are independent. Every spanning tree of the
resulting graph with apex spans all spokes, by propagation.
All forests are independent and all graph cycles have just
been proved dependent, as required.
\end{proof}

A family of such crossings on vertex-disjoint squares may be
implemented one at a time. A later square retains the independent
spokes at its nine vertices, and the entire restriction spanned
by them keeps all its ranks, since loss of rank under contraction
is nondecreasing with the subset. In particular the cell rule
persists there. The proof of \eqref{eq:loss} is needed even when
both signals at a crossing have other occurrences in the same
large construction.

\section{Two projections of each marked row point}\label{sec:readings}

We will use just the words
\begin{equation}\label{eq:targets}
                 z=xy,\qquad x\in B,\quad y\in P\setminus B .
\end{equation}
Recall $P=E(M)\setminus\cl_M\{f,g\}$. We first specify the
projections in the root. We then make copies at translated
positions, without contracting the root itself. In root
calculations we omit the multiplier $T$.

\subsection{The two quotients}

Put $I_g=gB$, the vertical edges in the root. Contracting
$I_g$ identifies vertices with the same $i$ in \eqref{eq:grid}.
For each $x$ also contract one horizontal edge, as follows:
\begin{equation}\label{eq:cg}
 C_g(x)=I_g\cup\{m_g(x)\},\qquad
 m_g(a)=fc,\quad m_g(b)=m_g(c)=fa .
\end{equation}
We use the two extremes $c^2,a^2$ in that order as terminals.
Interchange $a,b$ and $f,g$ to define $C_f(x)$, with terminals
$c^2,b^2$. In both cases the middle position is merged with
the extreme which leaves the two indicated row coordinates
independent, as shown in Figure~\ref{fig:projection}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.48cm,y=1.02cm,base/.style={gray!55,line width=.75pt},
 kill/.style={mrink,line width=1.6pt},
 extra/.style={copper,line width=1.7pt}]
\foreach \shift/\captext/\before/\after in
 {0/{x=a}/{ac}/{a^2},4.25/{x=b,c}/{xc}/{xa}}{
 \begin{scope}[shift={(\shift,0)}]
  \draw[base] (0,0)--(2,0) (0,1)--(1,1);
  \draw[kill] (0,0)--(0,2) (1,0)--(1,1);
  \ifdim\shift pt=0pt\draw[extra] (0,0)--(1,0);
  \else\draw[extra] (1,0)--(2,0);\fi
  \foreach \u/\v/\lab in {0/0/c^2,1/0/ac,2/0/a^2,0/1/bc,1/1/ab,0/2/b^2}{
   \fill (\u,\v) circle(1.8pt);
   \node[above right,inner sep=2.5pt] at (\u,\v) {\small$\lab$};}
  \node[mrink] at (1.65,1.84) {$\captext$};
  \draw[-{Stealth[length=4pt]},thin] (1,-.16)--(1,-.7);
  \fill[mrink] (0,-1.02) circle(2pt) (2,-1.02) circle(2pt);
  \draw[mrink,densely dashed] (0,-1.02)--(2,-1.02);
  \node[below] at (0,-1.02) {\small$\before$};
  \node[below] at (2,-1.02) {\small$\after$};
  \node[fill=white,inner sep=1.4pt] at (1,-1.02) {\small$xy$};
 \end{scope}}
\end{tikzpicture}
\caption{Projection along $g$. Contract the three dark vertical
edges and the highlighted horizontal edge. The two remaining
vertices represent $xc,xa$, in that order. The dashed span
contains the image of $xy$, which may coincide with an endpoint.
Exchange $a,b$ and $f,g$ for the second projection.}
\label{fig:projection}
\end{figure}

\begin{lemma}\label{lem:twoends}
Modulo $C_g(x)$, the words $xc,xa$ correspond in order to
the two independent terminals, and $xy$ is a nonloop in their
span. Modulo $C_f(x)$ the analogous pair is $xc,xb$.
\end{lemma}
\begin{proof}
The four contracted edges form a forest on the six vertices
with two components. For $x=a$ the tracks $i=0,1$ join,
leaving $ac,a^2$ separated. For $x=b,c$ the tracks $i=1,2$
join, separating $xc$ from $xa$. These are graphic statements
by Lemma~\ref{lem:graphic-array}. In the rank-three $x$-row, $xg$ is
contracted and two independent points survive. The loss on
the row is therefore exactly one. Since $y\ne g$ and $M$ is
simple, $xy$ survives. The other direction follows by symmetry.
\end{proof}

\subsection{Consistency at translated positions}

A vertical copy of the construction for $xy$ at level $k$
uses $T_k=T(c/b)^k$, the six positions $T_k\Sym^2 B$ and
the point $T_kxy$. Contract $T_kC_g(x)$ and retain as ordered
terminals $(0,-k),(2,-k)$. The horizontal copy uses $T(c/a)^k$,
$C_f(x)$ and $(-k,0),(-k,2)$. For brevity call the point
with its two terminals a \emph{reading}. Copies with the
same $x,y$ and direction have the same prescription.
At a positive level use at most one reading in each direction.

The graphic restriction below has an apex $o$ and all edges
between a chosen list of vertices. A vertex also denotes its
spoke. Write $[p,q]$ for the edge between vertices $p,q$,
with $[p,o]=p$ and $[p,p]$ a loop. To match vertices means
to contract their connecting edge. Write $p\doteq q$ if that
edge is already a loop, possibly after other contractions.
Then the spokes are parallel or both loops. The converse need
not hold in a nongraphic ambient minor.

\begin{lemma}[Placement and comparison]\label{lem:layout}
For any finite list of readings and any prescribed finite number
of extra vertices and unit cells, a sufficiently large power
continuing $Q$ has a minor with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The six root vertices, both terminals of every reading,
the extra vertices and three vertices of each extra cell are
distinct in a complete graphic restriction with apex. The
root square survives in the span of its six vertices.
\item Each extra cell has three vertices $z,p,q$ and a point
$h$ giving triangles
\begin{equation}\label{eq:cell}
             \{h,[z,p],q\},\qquad\{h,[z,q],p\}.
\end{equation}
\item A reading is a nonloop spanned by its two terminals.
Two readings with the same prescription become parallel when
their ordered terminals are matched in pairs. This comparison
also holds with the true root point $Txy$ when the corresponding
root edges $TC_g(x)$ or $TC_f(x)$ are contracted and the terminals
are matched to the extremes of the root.
\end{enumerate}
\end{lemma}

\begin{proof}
Choose $n\ge1$ so that the levels $k=40l$, $1\le l\le n$,
suffice in both directions. Put $L=40n+5$. Protect the six
root vertices and the two strips
\[
       0\le i\le2,\ -L\le j<0,\qquad
       0\le j\le2,\ -L\le i<0 .
\]
We first describe a placement leaving the strips available for
comparisons. All routes follow lattice edges.

\smallskip\noindent
\emph{Routes from the strips.}
Use these paths, turning upwards at the end of the last
horizontal segment of each path:
\begin{itemize}
\item From $(0,-k)$ go left to column $-40(n+1+l)$.
From $(2,-k)$ go right to column $40(l+1)$.
\item From $(-k,2)$ go straight upwards. From $(-k,0)$
go down to row $-40(n+1+l)$, then right to column
$40(2n+3+l)$.
\end{itemize}
For $(0,0)$ contract the edge to $(0,-1)$. From there go left
to $(-1,-1)$ and by a unit staircase in the negative quadrant
to $(-12,-12)$. Continue left to column $-40(2n+3)$ and turn
upwards. From $(2,0)$ go right to column $20$ and turn upwards,
and from $(0,2)$ go straight upwards.

From $(1,1)$ go to $(2,1)$, up to $(2,12)$, right to $(10,12)$
and then upwards. For $(1,0)$ use $(2,-1)$ as a provisional
terminal, going right to column $40$ and then upwards.
For $(0,1)$ use $(-1,2)$, going up to $(-1,12)$, left to
$(-12,12)$ and then upwards. Reserve the two paths
\[
    (1,0),(1,-1),(2,-1)\qquad\text{and}\qquad
    (0,1),(-1,1),(-1,2)
\]
for contraction \emph{after} the comparisons. Their interiors
are disjoint. They will attach the two missing vertices to
the complete graph. The extreme terminals for comparisons at
the root already have routes.

The routes avoid the protected sets except at the stated
positions. The transverse meetings are at least four steps
from any turn or endpoint and have disjoint $3$ by $3$
neighborhoods. Indeed the downward segments in negative columns
cross the horizontal paths in rows $-12$ or below, and the
longer horizontal and vertical runs there use different
multiples of $40$. The short paths around the root need no
transverse meetings.

\smallskip\noindent
\emph{Cells and connections.}
Farther to the right, use separate unit cells with lower left
vertex $z$, lower right $p$ and upper left $q$. Contract the
upper right spoke. Opposite edge pairs were independent modulo
that spoke by the forest test. Thus the cell point satisfies
\eqref{eq:cell}, since the two edges at the contracted corner
are now parallel to the corresponding spokes. Send $q$ straight
up, and $z,p$ left and right by twenty steps respectively before
turning up. Space these cells by at least eighty columns, also
leaving that margin from earlier routes. Extra vertices can use
further vertical columns with the same spacing.

Above all turns assign one distinct horizontal level to each
desired pair of terminals, spaced by twenty steps. Connect
their two columns at that level. Keep the fifth edge from the
left on this horizontal path, spaced away from all vertical
columns, whose mutual gaps are at least ten. Use
Lemma~\ref{lem:crossing} at every transverse meeting of unrelated
paths and keep ordinary incidences at junctions. Contract the
remaining route edges except the one reserved edge for each pair.
This gives the complete graphic restriction, with the two
provisional terminals still in place. Duplicates of graph edges
are parallel. No distinct strip vertices were identified, apart
from the first edge at $(0,0)$. In particular every selected translated
square and the root have retained their six independent vertices.
All the required points in their spans are preserved.

\smallskip\noindent
\emph{Comparison.}
Take levels $0\le k<l$ in the vertical strip with the same
prescription, allowing the root at level zero. Contract the two
local sets of four edges and match corresponding extreme
terminals. Before other local contractions or the reserved
paths, temporarily contract all vertical edges in track $i$
between heights $-l$ and $2-i-k$, for $i=0,1,2$.
The two common extremes remain independent by the graphic
restriction. Indeed the same two tracks merge at each end and
the third stays separate. The contracted edge at $(0,0)$
either lies along track zero or has no effect on the comparison.

For $k\le t<l$ the point $(T_t/b)gz$ is spanned by the
temporary and local vertical edges. To see this, replace the
two letters of $z$ by all basis words of degree two. A word
$a^i b^j c^{2-i-j}$ gives the step from height $j-t-1$ to
$j-t$ in track $i$. The triangle $bcg$ therefore makes
$T_tz$ and $T_{t+1}z$ parallel or both loops in this quotient.
The endpoint labels are nonloops there by Lemma~\ref{lem:twoends}
and preservation of their common terminal span. Removing the
temporary contractions preserves the conclusion for the same
reason. Use $(T(c/a)^t/a)fz$ for the horizontal comparison.

These are closure relations modulo just the two local sets and
the matching edges. They persist through the other local
contractions and the two reserved paths. The final graphic
restriction keeps the required terminal pairs independent and
retains all six root vertices. The graph edges corresponding to
the original local edges agree with them up to parallelism.
This proves all three assertions.
\end{proof}

\section{Putting the projections on the edges of a clique}\label{sec:copies}

The next step passes from several copies of a two-terminal
point to a product. We use the extra cells only to create
vertices representing oriented differences of input vertices.
This description refers to matroid contractions. No field
operation is being assumed.

\subsection{A consequence of the two cell triangles}

\begin{lemma}\label{lem:diff}
In \eqref{eq:cell} regard $z,p$ as ordered inputs and $q$
as a fresh output vertex. Contract $h$. The output spoke
$q$ agrees up to parallelism with $[z,p]$ if the latter is
a nonloop, and vanishes otherwise. Moreover:
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $p\doteq o$, then $q\doteq z$.
\item For two disjoint cells, matching the ordered inputs
in pairs gives $q_1\doteq q_2$. This implication holds in
any further contraction in which the input matching edges
are loops.
\end{enumerate}
Many such cells can be attached by matching their input vertices
with members of a fixed independent list of spokes. If each
output is fresh, contracting all their $h$ preserves the ranks
on the span of that list.
\end{lemma}
\begin{proof}
The first triangle gives the statement about $[z,p]$, and
the second gives \textup{(i)}. First match just the two input
pairs of two cells. The two points $h_1,h_2$ are independent
even modulo the inputs. Indeed, contracting the inputs turns
each $h_i$ into a point parallel to its fresh $q_i$. The
nonvanishing follows because $q_i$ was outside the input span
and is spanned by $h_i,[z_i,p_i]$.

Now match the two outputs by their graphic edge. The common
three spokes in this quotient remain independent. Both $h_i$
are in the intersection of the two lines in \eqref{eq:cell},
whose union has rank three, so together they have rank at
most one. Thus the output matching edge is in the closure
of $h_1,h_2$ modulo input matching. This is the stronger
conclusion that the \emph{edge} vanishes, and is preserved
whenever the input matching edges and the two $h_i$ are
contracted or already loops.

Finally, use distinct formal input vertices and attach them to
the specified spokes by edges of a forest with these formal
vertices as leaves. Contracting the forest preserves all target
vertices. Modulo all targets, every $h$ is again parallel to
its own independent fresh output. Hence the set of $h$ is
skew to all targets, as asserted.
\end{proof}

\subsection{The initial factor}

At the root keep the six basis labels $\Sym^2 B$ and the six
edges $I_f,I_g$. For every word in \eqref{eq:targets} attach
a fresh vertical reading to the ordered vertices $xc,xa$ and
a horizontal one to $xc,xb$, by contracting the matching edges.
Call these points $d_g(xy),d_f(xy)$ respectively.
All reading terminals are leaves in these attachments. The root
and each of the two terminals of each reading keep their indicated
ranks. In particular we have
\begin{equation}\label{eq:attach}
\begin{aligned}
 d_g(xy)&\in\cl\{xc,xa\},&
 d_g(xy)&\parallel xy \ \text{modulo } C_g(x),\\
 d_f(xy)&\in\cl\{xc,xb\},&
 d_f(xy)&\parallel xy \ \text{modulo } C_f(x).
\end{aligned}
\end{equation}
Indeed the extreme terminals and the indicated row coordinates
are identified by the quotient edges, so the comparisons with
the root in Lemma~\ref{lem:layout} apply.

The auxiliary factor below may depend on $s$ and the ambient
power. The prescribed square $Q$ is fixed throughout.
Call the resulting labelled restriction on the six vertices,
six edges and these attached points $N$. It has rank six. We
allow parallel labels. The remaining points of $TQ$ are kept
in the ambient matroid but need not yet belong to $N$.

\begin{proposition}\label{prop:initial}
For every $s\ge2$, in a sufficiently high continuation of $Q$
one can carry out the construction of $N$ as part of a minor
giving a product of $N$ with $G_s$. The root square survives
in the span of one specified column, with \eqref{eq:attach}
holding there.
\end{proposition}
\begin{proof}
Use vertices $1,\ldots,s,*$ of the target clique, in that
order. The symbol $*$ is a vertex of this target graph,
distinct from the apex $o$ of the auxiliary graphic restriction.
Give each $i\ne *$ a list $U_i$ of six independent auxiliary
vertices indexed by $\Sym^2 B$, all lists disjoint. Use the
actual root for $U_1$. There will be a six-vertex list $D_e$
at each target edge $e$.

\smallskip\noindent
\emph{Constructing the lists.}
Set $D_{i*}=U_i$. For $i<j\le s$ and each coordinate $r$,
use one fresh cell with inputs matched to $U_i(r),U_j(r)$
in that order. Its output is $D_{ij}(r)$. At every $D_e$
take the six spokes and the graph edges corresponding to
$I_f,I_g$, and attach readings with the same prescriptions
as at the root, using the same coordinate pairs in that list.
All the formal terminals and cells are provided at once by
Lemma~\ref{lem:layout}. Make the leaf attachments before
contracting the cell points $h$. Every list has six distinct
vertices at this stage.

By Lemma~\ref{lem:diff} the $6s$ original spokes stay independent
and their entire span retains its ranks. For $i<j\le s$,
\begin{equation}\label{eq:diff}
              D_{ij}(r)\parallel [U_i(r),U_j(r)] .
\end{equation}
In particular, on any target forest the lists together are
independent. The corresponding edges on the original vertices
form six copies of that forest, sharing only the apex $o$
when $*$ occurs. Thus any two distinct lists have joint rank
twelve, and all labels at a given edge are in the span of its
six spokes.

\smallskip\noindent
\emph{Comparing columns.}
Match two lists coordinatewise by six graphic edges. Their
joint rank drops by at most six and is now at most six.
Hence both lists retain rank six. All corresponding labels
become parallel. For the graphic labels this follows from
the matching edges. For the attached readings it follows
from Lemma~\ref{lem:layout}, since their formal terminals
are now matched. These comparisons remain valid after the
cell contractions: the requisite edges are in the closure
of the matching edges and the attachment forest already
before those contractions. No label can vanish, since each
list kept its rank. The two labelled restrictions therefore
coincide as matroids. This proves the column condition with
the restriction $N$ at $1*$.

\smallskip\noindent
\emph{Comparing three edges.}
Let $i<j<k$ with $k$ possibly $*$. Put $u=ij$, $v=jk$,
$w=ik$. Contracting $D_u$ makes $D_w$ and $D_v$ equal
coordinatewise in the sense of $\doteq$. Indeed
\eqref{eq:diff} matches $U_i,U_j$, and
Lemma~\ref{lem:diff}\textup{(ii)} applies to the cells
for $w,v$ when $k\ne *$. For $k=*$ the matching is direct.
Likewise, contracting $D_v$ matches $D_w,D_u$. In the case
$k=*$ this uses Lemma~\ref{lem:diff}\textup{(i)} with the
second input set to $o$.

Fix any one label and write $d_e$ for its occurrence at edge
$e$. The closure relations used in the column comparison
hold whenever the list matching edges vanish. Consequently
\begin{equation}\label{eq:three}
 d_w\in\cl(D_u\cup\{d_v\})\cap\cl(D_v\cup\{d_u\}).
\end{equation}
The two lists $D_u,D_v$ are skew and $d_u,d_v$ are nonloops
in their respective spans. Modulo $d_u,d_v$ the lists remain
skew. The intersection in \eqref{eq:three} now has rank zero.
Thus $d_w\in\cl\{d_u,d_v\}$, and the three labels form a
triangle, since any pair is independent.

\smallskip\noindent
\emph{The product.}
For this label the $s$ occurrences on the edges $i*$ are
independent, by the direct sum on their lists. Triangle
relations imply that the edges of any path span the edge
joining its ends. Thus all cycles are dependent and each
spanning tree spans the independent star. This proves the
graphic row condition. All columns together have rank $6s$,
since the original lists are independent and span every
output. The rectangle argument of Section~\ref{sec:graph}
now gives the product. Neither the leaf attachments nor the
cell contractions changed the ranks on the root, and the
attached points there remain in its span.
\end{proof}

\section{Recovering the prescribed square}\label{sec:extraction}

The two projections were taken in a rank-six space, but the
point to be recovered is known to lie in a specified rank-three
row. This reduces the reconstruction to one intersection for
each word in \eqref{eq:targets}.

\begin{lemma}\label{lem:lift}
In the retained root, for $x\in B$ and $y\in P\setminus B$,
\[
        xy\in \cl\{d_g(xy),xg\}\cap\cl\{d_f(xy),xf\}.
\]
Each of these spans is a line and together they have rank three.
\end{lemma}
\begin{proof}
For the first direction put $C=C_g(x)$ and $d=d_g(xy)$.
By \eqref{eq:attach}, $C\cup\{d\}$ has rank five and spans
$xy$. The set $xB$ has rank three and, together with $C$,
spans the whole root, since $xc,xa$ are independent modulo $C$.
The two spans of $xB$ and $C\cup\{d\}$ therefore intersect
in rank at most $3+5-6=2$. Both contain $xg$ and $d$,
which are independent since $xg\in C$ and $d$ survives
modulo $C$. Both also contain $xy$. This proves
$xy\in\cl\{d,xg\}$. Interchanging the directions proves the
other assertion. The lines are distinct since $y,f,g$ are
independent in $M$ and hence $xy,xf,xg$ are independent in
the $x$-row. Both lines lie in that row span.
\end{proof}

\begin{theorem}\label{th:extract}
Let $M$ be a finite simple rank-three matroid in which every point
lies on at least two long lines. If an ordinary square $Q$ occurs
in powers of unbounded degree, then $Q$ is representable over a
division ring. In fact for each $s\ge2$ a sufficiently high
continuation has a minor giving a product of $Q$ with $G_s$.
\end{theorem}
\begin{proof}
Choose $B,f,g,H,P$ by Lemma~\ref{lem:prune}. We record an
order in which the missing labels of $Q$ can be adjoined.
An available label is one already present throughout a product,
with the true point at the root edge. At every step we use
Lemma~\ref{lem:private} with that specified point. For two
distinct letters $x,y$, the row spans of $xB$ and $yB$
have overlap one: extend $x,y$ to a basis to obtain five
independent words in their union of spans, and use their
common point $xy$ for the reverse bound.

\begin{enumerate}[label=\textup{(\arabic*)}]
\item Start with the product in Proposition~\ref{prop:initial}.
Use Lemma~\ref{lem:lift} for every $x\in B$, $y\in P\setminus B$.
The two lines have overlap one and all four defining points
are available. Now $xB$ is available for every $x\in P$.
\item For distinct $x,y\in P$, intersect the spans of $xB,yB$
to add $xy$. Intersect $xB$ also with $fB$ and $gB$ to add
$xf,xg$ if needed. Here $fB=I_f$ and $gB=I_g$ were present
from the start.
\item For $h\in H$ choose two points $p,q\in P$ on a long line
through $h$ other than $H$. First take $x\in B$. In the
$x$-row, the two lines spanned by $xf,xg$ and by $xp,xq$
have overlap one. All four defining labels are available,
including $xx$ if $x=p$ or $x=q$, since it is then a basis
word. These intersections give $xh$ for $x\in B$, so $hB$
is available for every $h\in H$. Now for $x\in P\setminus B$
intersect the row spans of $xB$ and $hB$ to obtain $xh$.
\item For distinct $h,h'\in H$ use the spans of $hB,h'B$
to give $hh'$. Finally, for any letter $x$, take two distinct
long lines through $x$ and two other points on each. In
the $x$-row the corresponding two pairs of off-diagonal
products span distinct lines through $xx$. Use them to
adjoin $xx$.
\end{enumerate}

Skip labels already present. To implement this finite list
for $K_{s+1}$, first expand that graph by one private triangle
per edge repeatedly, once for each required point, retaining
a distinguished original edge. Each expansion has connected
cycle matroid. A large enough clique contains the final
expanded graph as a subgraph, with $1*$ the distinguished
edge. Restrict the product of Proposition~\ref{prop:initial}
to that graph, then undo the expansions one at a time by
Lemma~\ref{lem:private}. Each application preserves every
remaining point of the root in the old span, so the prescribed
incidences used above persist. Discard all auxiliary labels.
This gives the required product with $Q$.

The square $Q$ is connected. Each row is connected and any
two rows share their product label. Its rank is six, so
Proposition~\ref{prop:graphic} gives the representation.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:boundary}]
Only the implication from unbounded degrees to field
representability in rank at most three remains. Ranks at most
two are representable over any sufficiently large field by
choosing distinct points of a projective line as needed.
In rank three simplify and use Lemma~\ref{lem:prune}.
The remaining restriction inherits powers in unbounded degrees
by Section~\ref{sec:prelim}. If nonempty, choose a square
occurring for unbounded degrees and apply
Theorems~\ref{th:extract} and~\ref{th:descent}. This
represents the remainder over a field. Restore the removed
points as in Lemma~\ref{lem:prune}, and finally restore the
parallel classes and loops. Corollary~\ref{cor:higher} gave
the complementary examples.
\end{proof}

\section{A certificate for all proper minors}\label{sec:cert}

This section is independent of the proof of the rank threshold.
We give the finite verification of Theorem~\ref{th:minors}.
The two coordinate tables in Appendix~\ref{app:data} and the
rules below specify all the inputs. The source bundle also
contains executable checks.

\subsection{The complete list of nonbases}

Use $16$ line lists: $\cB,\cP,\cH$, the five labels
$X,Z,Q_s,Q_\beta,Q_w$ and the twelve triples in
\eqref{eq:twelve}. Use also the following $31$ plane lists,
where juxtaposition means union:
\begin{equation}\label{eq:planes}
\begin{array}{ll}
 \mathcal E,\quad\cB\cP ZV,\quad\cB\cH XU,\quad
 \cP XU,\quad\cH ZV,\\
 \cP NJ,\quad\cH IJ,\quad M I N J R_1,\quad
 J B_w P_\beta H_s,\quad J B_w P_s H_\beta,\\
 B_s M I R_s,\quad B_\beta M N R_\beta,\quad B_w I N R_w,\\
 P_s H_s Y Q_s D_*,\quad P_\beta H_\beta Y Q_\beta C,\quad
 P_w H_w Y Q_w,\\
 W_{xy} B_x P_y H_y &(x,y\in\mathcal S,\ x\ne y),\\
 U V B_x Q_x,\quad J I B_x P_x,\quad J N B_x H_x &(x\in\mathcal S).
\end{array}
\end{equation}
Let $\mathcal F$ be the four-subsets containing three labels
of a line list or contained in a plane list. Every such set is
dependent by the incidences in Section~\ref{sec:configuration}.
For the two enlarged projection lists use $YQ_sD_*$ and
$YQ_\beta C$. For the two lists with $J B_w$ use $w=s\beta$
in either order. Taking the union, with repetitions removed,
gives $|\mathcal F|=1\,061$.

\begin{lemma}\label{lem:bad}
The nonbases of $R$ are exactly $\mathcal F$.
\end{lemma}
\begin{proof}
Use the splitting matrices of Section~\ref{sec:algebra}.
Each entry of the four-by-four column matrix becomes an
eight-by-eight matrix in the tensor product of the three
two-dimensional factors, in the order $(a,d),(b,u),(e,f)$.
A dependence over $D'$ implies singularity of the resulting
$32$ by $32$ matrix. Indeed a nonzero right kernel column
over $D'$ gives a nonzero block matrix in the kernel after
splitting. The generic determinant then vanishes identically
and vanishes at every specialization with denominators nonzero.

Use the field
\begin{equation}\label{eq:field}
        F_*=\FF_2[t]/(t^{19}+t^5+t^2+t+1).
\end{equation}
We encode $\sum_{i=0}^{18} b_i t^i$ by the integer
$\sum_i b_i 2^i$. To check that this is a field, start at $1$
and successively multiply by $t$. The first $2^{19}-1$ values
are distinct and nonzero, and the next value is $1$.
With decimal encodings use
\[
          (s,B,T,E,F)=(24321,301001,190299,76132,481117).
\]
Here $E,F$ are the squares in \eqref{eq:squares}, so
$E_0=E/B$ and $F_0=F/B$. Take the unique square roots in
$F_*$ by raising to $2^{18}$. This is a valid specialization:
the splitting formulas involve only sums and products of the
parameters, their indicated roots and inverses of nonzero
parameters. Equivalently one can work first in the rational
function field in the square roots of $s,B,T,E,F$.

For each four-subset form the block matrix by
\eqref{eq:array}, \eqref{eq:shared}, \eqref{eq:plane}
and the formulas for the remaining columns. Ordinary elimination
over $F_*$ gives
\[
    \begin{array}{c|rrr}
          \text{block rank}&16&24&32\\\midrule
          \text{number of four-subsets}&5&1\,056&16\,489 .
    \end{array}
\]
There are $\binom{27}4=17\,550$ four-subsets. The $16\,489$
nonsingular ones must be bases and the $1\,061$ in $\mathcal F$
are dependent. This exhausts the list. The split calculation
is implemented in \texttt{anc/split.py}.
\end{proof}

\subsection{An independent symbolic verification}

One may avoid numerical specialization altogether. We give the
details to clarify why the following determinant works over
the division ring. For a square submatrix $A=(a_{ij})$ of the
column array put
\[
     \operatorname{rdet} A
       =\sum_{\sigma\in S_n}\operatorname{sgn}(\sigma)
              a_{1,\sigma(1)}\cdots a_{n,\sigma(n)} .
\]
Keep the factors in row order. This is the transposed
Manin-matrix determinant of \cite{CFR}.

\begin{lemma}\label{lem:rowdet}
If the column forms commute, the matrix $A$ is invertible
if and only if $\operatorname{rdet} A\ne0$.
\end{lemma}
\begin{proof}
Form the exterior algebra on generators $\theta_j$ commuting
with the scalars, with $\theta_j^2=0$ also in characteristic
two. The elements $\eta_i=\sum_j a_{ij}\theta_j$ square to
zero and anticommute. Indeed the entries in each row commute
and $[a_{ij},a_{kl}]=[a_{il},a_{kj}]$ by comparing coefficients
in the commutators of the column forms. The top coefficient
of $\eta_1\cdots\eta_n$ is $\operatorname{rdet} A$.
Thus the expression alternates in rows. Expanding with one
row moved to the front gives
\[
       A C=(\operatorname{rdet} A)I_n,\qquad
       C_{jk}=(-1)^{j+k}\operatorname{rdet} A_{\widehat k,\widehat j},
\]
where the hat means omission. A nonzero determinant therefore
gives a right inverse. Conversely if $A$ is invertible and its
determinant vanishes, $C=0$. For $n>1$ an invertible matrix has
an invertible submatrix of order $n-1$, by choosing independent
columns after dropping one row. The commutation conditions are
inherited, so induction contradicts $C=0$. The case $n=1$
is immediate.
\end{proof}

In characteristic two use the squarefree basis in the order
$a,d,b,u,e,f$ and coefficients in
$\FF_2[s,s^{-1},T,B,E,F]$. Reduce products by
\eqref{eq:squares} and \eqref{eq:brackets}. By its permutation formula, the row determinant is
alternating in columns and multilinear over the center.
Since all columns are central combinations of $g,h,p,q,X,Y,Z$, it suffices to
compute the $\binom74=35$ row determinants on these seven
columns. Expand the central coefficients by exterior products.
The program \texttt{anc/symbolic.py} finds the same $1\,061$
zero determinants, checking the sets themselves. The numbers
of independent pairs, triples and four-subsets are respectively
$351$, $2\,900$ and $16\,489$.

\subsection{Deletion and contraction}

\begin{proof}[Proof of Theorem~\ref{th:minors}]
For each deletion label $e$, construct the other $26$ vectors
over $F_*$ by Appendix~\ref{app:data}. For each four-subset
of them, compute its determinant over $F_*$. The check is that
the determinant vanishes exactly on the members of $\mathcal F$
avoiding $e$. One can use the six two-row minors of the first
pair of columns and the six of the second pair. Multiply each
minor by the one on the complementary rows and add the six
products. All signs are positive in characteristic two. For
$27\binom{26}{4}=403\,650$ comparisons there are zero
discrepancies. Thus all single deletions have exactly the
specified bases. This computation is in \texttt{anc/deletions.py}.

For $21$ labels $x$ there is a triangle $\{x,a,b\}$ among
the line lists. In the model deleting $a$, contract $x$ and
put $a$ back parallel to $b$. This represents $R/x$, since
$a,b$ are parallel nonloops there.

The remaining labels are $U,V,M,I,N,J$. For $x\in\{U,V\}$
put $y=M$, and for $x\in\{M,I,N,J\}$ put $y=U$.
No member of $\mathcal F$ contains $x,y$ together, by the
lists. Hence every triple containing $y$ in $R/x$ is a basis.
Contract $x$ in the deletion model for $y$, then put back $y$
off every line through two of the $25$ remaining points.
Such a choice exists: the projective plane of order $q=2^{19}$
has $q^2+q+1$ points and at most $\binom{25}2=300$ forbidden
lines of $q+1$ points each. This gives all six remaining
contractions over the same field. Every proper minor is a
minor of a single deletion or contraction.
\end{proof}

\paragraph{An explicit check of the contractions.}
For each projection in the last proof, take the first nonzero
entry of the column for $x$ as pivot. Use it to clear the
same entry of the other columns, then omit that coordinate.
In the six cases of free insertion the vector
$(1,\tau,\tau^2)^{\mathsf T}$ works with the following integer
encodings in $F_*$:
\[
\begin{array}{c|cccccc}
     x & I & J & M & N & U & V\\\midrule
     y & U & U & U & U & M & M\\
     \tau & 2 & 2 & 2 & 1 & 1 & 2
\end{array}
\]
Here $2$ is the encoding of the residue class of $t$ in
\eqref{eq:field}. All $27\binom{26}3=70\,200$ triples of these
models are checked by \texttt{anc/contractions.py}.
For a contraction by $x$, a triple is a basis precisely when
adjoining $x$ gives a four-subset outside $\mathcal F$.

\section{Size and degree}

\paragraph{Size of an obstruction.}
Let $n_4$ be the least size of a rank-four matroid having
ordinary powers in every degree but no field representation.
For at most eight elements even a symmetric square forces a
field representation \cite[Theorem~7.1]{Cui}. Together with
Theorem~\ref{th:obstruction} this gives $9\le n_4\le27$.
What is $n_4$? Theorem~\ref{th:minors} rules out obtaining
a smaller example by taking a minor of this one.

\paragraph{Degree in rank three.}
For $n\ge3$ let $d_3(n)$ be the least positive integer $d$
such that every rank-three matroid on at most $n$ elements
admitting an ordinary power through degree $d$ is representable
over a field. Theorem~\ref{th:boundary} makes $d_3(n)$ finite.
Indeed, each nonrepresentable matroid in this finite list
fails at some degree, and failure persists at all larger
degrees by restriction. How fast can $d_3(n)$ grow with $n$?
In rank four there is no such degree even with the size fixed
at $27$.

\clearpage
\appendix
\section{Coordinates for the deletion models}\label{app:data}

Each row of Table~\ref{tab:frames} is a separate construction
over $F_*$ of \eqref{eq:field}. In both tables \texttt{v} in
a subscript means $\beta$, \texttt{D} denotes $D_*$ and the
first column specifies the point to omit. Each group of five
hexadecimal digits encodes one field element, with the least
significant bit the constant coefficient. Read the entries of
each vector from left to right in the order $g,h,p,q$.

\begin{table}[ht]
\centering
\caption{Initial parameter and three vectors for each deletion.}
\label{tab:frames}
\medskip
{\footnotesize\ttfamily\renewcommand{\arraystretch}{1.14}
\setlength{\tabcolsep}{4.4pt}
\begin{tabular}{@{}lcccc@{}}\toprule
{\normalfont Omit} & $s$ & $X$ & $Y$ & $Z$\\\midrule
Bs & 59a4e & 44b0d\,7a7f2\,00000\,4f618 & 26cae\,6107d\,14130\,7faa3 & 014a0\,00000\,3b1ae\,678a9 \\
Bv & 56ce2 & 332e3\,251ad\,00000\,151b9 & 6f0b0\,2a31a\,0dcec\,3442a & 7b023\,00000\,4e8a5\,4a11d \\
Bw & 2586c & 7a732\,437c1\,00000\,7b590 & 1e8dd\,7318d\,647c3\,7c591 & 585e7\,00000\,2ecaf\,41729 \\
C & 3badf & 356a9\,189a3\,00000\,473c1 & 3c420\,68cd8\,74f04\,783bd & 5a80b\,00000\,132cd\,13c1b \\
D & 37b6d & 17f90\,55cdd\,00000\,2a2cc & 78547\,1f6e4\,3054e\,44cd1 & 4e111\,00000\,43afa\,730a8 \\
Hs & 2d38d & 63ae2\,4a080\,00000\,50eb4 & 716e8\,24497\,50eb4\,5a5c1 & 24497\,00000\,39f23\,3b668 \\
Hv & 30a27 & 58d19\,73981\,00000\,2a7d0 & 61526\,461a8\,2a7d0\,65016 & 461a8\,00000\,3dd0f\,12ca7 \\
Hw & 13042 & 6ca1b\,12edd\,00000\,7d643 & 68eca\,0aa71\,7d643\,5caee & 0aa71\,00000\,300f5\,7a017 \\
I & 0c496 & 4cd40\,4cd48\,00000\,3bf3b & 433dd\,174c0\,31df6\,2bbcd & 3aeda\,00000\,12020\,5d0ef \\
J & 550cc & 44cef\,2e775\,00000\,07eec & 5968e\,3bffa\,0efb2\,1cb0a & 6023c\,00000\,49bf1\,48903 \\
M & 59761 & 4d1b9\,46f3c\,00000\,6fedd & 019a0\,0ca9f\,757c1\,73f5c & 59b07\,00000\,3eee5\,08e18 \\
N & 27808 & 0a23d\,0fe9f\,00000\,6e089 & 4b64d\,06a03\,07759\,6d304 & 1ad2e\,00000\,4a464\,1cd72 \\
Ps & 730bf & 65235\,24c1c\,00000\,18e6d & 40058\,11f16\,18e6d\,5f5d5 & 11f16\,00000\,3a7e0\,64c44 \\
Pv & 4b7b1 & 46e82\,3b359\,00000\,7054c & 1b5ff\,26d1b\,7054c\,40bbb & 26d1b\,00000\,06539\,206a6 \\
Pw & 29825 & 04d1e\,19b31\,00000\,72caf & 54c78\,3f0f5\,72caf\,26f56 & 3f0f5\,00000\,22248\,4d749 \\
Qs & 35955 & 2af98\,6110d\,00000\,4fcd5 & 7a3d3\,0d363\,24012\,727af & 239e9\,00000\,06103\,77486 \\
Qv & 61118 & 359fe\,72c4e\,00000\,4ebb3 & 35200\,25c06\,4a52c\,4479d & 41d4d\,00000\,72f27\,653f4 \\
Qw & 72057 & 7c278\,35534\,00000\,0a1ed & 13bfd\,6f590\,0a1ed\,62855 & 6f590\,00000\,1ea2d\,26ec9 \\
R1 & 3300b & 65f0f\,2e537\,00000\,41ba0 & 228aa\,6b41a\,27de5\,7b259 & 4740d\,00000\,4bb67\,64c3a \\
Rs & 7058c & 20e7c\,126d7\,00000\,51a0c & 1f8c4\,2cfa4\,7141f\,7b504 & 6d982\,00000\,5bb78\,6c626 \\
Rv & 60d1c & 419c1\,6636a\,00000\,31423 & 1d64b\,06753\,3d1dc\,33d6f & 5e815\,00000\,26e17\,7b521 \\
Rw & 317f4 & 1332b\,44836\,00000\,1d7c8 & 007da\,14abd\,58a81\,58cdf & 463a4\,00000\,46b9c\,5efd4 \\
U & 56a21 & 4cd7e\,0f61b\,00000\,7970c & 3b105\,5f04a\,20d40\,3fb59 & 29936\,00000\,599e1\,2577a \\
V & 43496 & 71fd1\,42f84\,00000\,44dcd & 5d433\,5291b\,06646\,1deed & 04c8e\,00000\,729e0\,4a00a \\
X & 601c7 & 034ea\,45938\,4c3ae\,52247 & 275f2\,2da8e\,31638\,59467 & 6bf83\,00000\,0256e\,53bf5 \\
Y & 5ac9e & 0b692\,76050\,00000\,2fafb & 374c4\,1c71c\,2fafb\,05427 & 1c71c\,00000\,0e2b5\,41494 \\
Z & 217d7 & 580d6\,49c51\,00000\,7679f & 3f736\,5a291\,4370e\,52119 & 63254\,07bc2\,6750b\,10435 \\
\bottomrule
\end{tabular}}
\end{table}

Start with $w=1+s$ and $\beta=w/s$. In the row omitting $J$
alone, set $\beta=\mathtt{72faf}$ and $w=\mathtt{36781}$ instead.
Use the displayed $X,Y,Z$ as given, even if one will later be
omitted. Generate the $27$ columns by the rules of
Section~\ref{sec:configuration}, including \eqref{eq:shared} and
\eqref{eq:plane}, using field arithmetic. The deletion models
need not satisfy the generator identities of
Section~\ref{sec:algebra}.

\clearpage
\subsection*{Replacements and final omission}

Make the following changes in the specified rows only. Always
use the initial $X,Y,Z$ from Table~\ref{tab:frames} on the
right side of a formula.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item When omitting $U$ or $V$, replace the three $Q$ columns
by $X+m Z$, using the indicated slopes in order:
\[
\begin{array}{c|ccc}
  \text{omit}&Q_s&Q_\beta&Q_w\\\midrule
 U & \mathtt{44fcf}&\mathtt{6524d}&\mathtt{0efc0}\\
 V & \mathtt{25733}&\mathtt{63878}&\mathtt{39b56}.
\end{array}
\]
\item When omitting $X$, replace $U$ by the vector with entries
$\mathtt{15da3},\mathtt{45938},\mathtt{00000},\mathtt{00c86}$.
When omitting $Z$, replace $V$ by the vector with entries
$\mathtt{776fc},\mathtt{00000},\mathtt{6750b},\mathtt{4ee00}$.
\item For the seven rows of Table~\ref{tab:triples}, replace
the indicated columns. An entry $(a,b,c)$ denotes the vector
$Xa+Yb+Zc$. A dash denotes the point to be omitted.
\end{enumerate}

\begin{table}[ht]
\centering
\caption{Coefficient triples replacing the six indicated columns.}
\label{tab:triples}
\medskip
{\small\ttfamily\renewcommand{\arraystretch}{1.12}
\setlength{\tabcolsep}{8pt}
\begin{tabular}{@{}lccc@{}}\toprule
{\normalfont Omit} & $R_1$ & $C$ & $D_*$\\\midrule
C & 00001\,00001\,6a8b4 & \multicolumn{1}{c}{\normalfont\textemdash} & 00001\,00001\,3badf \\
D & 00001\,00001\,42b4f & 6a3b5\,00001\,42b4f & \multicolumn{1}{c}{\normalfont\textemdash} \\
J & 00001\,00001\,10a8b & 1a333\,00001\,10a8b & 00001\,00001\,550cc \\
Qs & 00001\,00001\,2371f & 56c9b\,00001\,2371f & 00001\,00001\,3b6e8 \\
Qv & 00001\,00001\,09bfa & 3ca2a\,00001\,09bfa & 00001\,00001\,61118 \\
U & 00001\,00001\,76470 & 3a2c6\,00001\,76470 & 00001\,00001\,44fcf \\
V & 00001\,00001\,151b7 & 450a1\,00001\,151b7 & 00001\,00001\,25733 \\
\midrule
{\normalfont Omit} & $R_s$ & $R_\beta$ & $R_w$\\\midrule
C & 37985\,00001\,3badf & 284a2\,1fd26\,5bee5 & 4ef4d\,1fd26\,474ad \\
D & 70a44\,00001\,40d97 & 6a3b5\,00001\,02e27 & 5ac98\,00001\,702ba \\
J & 42f53\,00001\,550cc & 1a333\,00001\,72faf & 01269\,4482e\,0fbc6 \\
Qs & 04ad1\,35954\,6e49c & 56c9b\,00001\,6f306 & 42ba5\,5aa52\,262c3 \\
Qv & 04888\,00001\,61118 & 3ca2a\,00001\,60eae & 517f7\,00001\,3142a \\
U & 11ef0\,00001\,44fcf & 3a2c6\,00001\,6524d & 59632\,6bd8d\,0a76f \\
V & 7f493\,00001\,25733 & 450a1\,00001\,63878 & 6a5aa\,5a32e\,10a40 \\
\bottomrule
\end{tabular}}
\end{table}

Finally discard the named point. For example, in the first
row of Table~\ref{tab:triples}, omit $C$ and take
$R_1=X+Y+\mathtt{6a8b4}\,Z$. This uses the $X,Y,Z$ of the
row marked \texttt{C} in Table~\ref{tab:frames}. The two
tables and the exceptional constants specify $27\cdot26=702$
columns using $27\cdot13+40\cdot3+16=487$ field entries.

\clearpage
\section*{Verification and use of AI}
\phantomsection\addcontentsline{toc}{section}{Verification and use of AI}

Run \texttt{python3 -B anc/run.py} from the source directory
to check the symbolic rank table, the line and plane lists,
both printed tables, and all $27$ deletions and $27$ contractions. This also runs the independent block computation. The scripts use only the Python standard library.
These finite checks do not verify the arguments about unbounded
degrees. No formal proof assistant was used for this initial version;
a companion Lean~4 formalization is planned for a subsequent revision.

OpenAI Codex (GPT-6.3 Astra) assisted with mathematical exploration,
the construction of examples, development and checking of proofs,
literature searches, programming and preparation of the text.
The contributor is
\href{https://orcid.org/0009-0000-7935-6525}{Kevin Cui
(ORCID 0009-0000-7935-6525)}.

\begingroup
\small
\phantomsection
\endgroup
\end{document}